\documentclass[11pt,a4paper,twoside]{article}
\usepackage[width=153mm,top=28mm,bottom=28mm,headheight=15pt,headsep=7.5mm,footskip=12mm,centering]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace,fancyhdr,booktabs,microtype}
\usepackage[unicode,hypertexnames=false,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Eleven-dimensional supergravity with more than 24 Killing spinors},pdfauthor={Bodi Shaibat},pdfsubject={Mathematical physics}}
\allowdisplaybreaks[1]
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\pub}[2]{\href{https://doi.org/#1}{#2}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -.7ex minus -.2ex}{1.35ex plus .25ex}{\normalfont\large\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\normalsize\bfseries\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\renewcommand{\l@section}[2]{\@dottedtocline{1}{0pt}{1.75em}{#1}{#2}}
\renewcommand{\tableofcontents}{\par\medskip\centerline{\normalsize\bfseries Contents}\smallskip\begingroup\small\@starttoc{toc}\endgroup}
\makeatother
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\sub}[1]{\par\smallskip\needspace{3\baselineskip}\noindent\textit{#1.}\quad}
\newcommand{\claim}[2]{\subsection{#2}\label{sec:#1}}
\newcommand{\sect}[1]{\S\ref{sec:#1}}
\newcommand{\eqn}[1]{\hyperref[eq:#1]{(#1)}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Local classification above 24 supersymmetries}{opening}
\begin{center}
{\LARGE\bfseries Eleven-dimensional supergravity with\\[3pt] more than 24 Killing spinors\par}
\vspace{11pt}
{\large Bodi Shaibat\par}
\vspace{4pt}
{\small Independent research \enspace$\cdot$\enspace Undergraduate student, UNSW Sydney, Australia\par}
\vspace{2pt}
{\small \href{mailto:b.shaibat@student.unsw.edu.au}{b.shaibat@student.unsw.edu.au}
\enspace$\cdot$\enspace \href{https://orcid.org/0009-0007-8783-7960}{ORCID 0009-0007-8783-7960}\par}
\vspace{5pt}
{\small\itshape Version 1.0\quad $\cdot$\quad 30 December 2026\par}
\end{center}
\begin{abstract}
Michelson's plane wave has 26 independent real Killing spinors. Can a nonmaximal solution have more? Is the wave unique at 26? We propose a local classification of smooth bosonic solutions of classical source-free eleven-dimensional supergravity with more than 24 Killing spinors. The only possibilities are the maximally supersymmetric backgrounds and Michelson's wave. We analyse spinor transport on plane waves with rotating flux, then use Penrose limits in every null direction to constrain the spacetime four-form. At 26 the pointwise constraints admit a quaternionic four-form. The flux equation rules it out. A triality argument rules out exactly 25 spinors.
\end{abstract}
\noindent{\small\textit{Keywords.} Eleven-dimensional supergravity, Killing spinors, plane waves, Penrose limits.\\
\textit{2020 Mathematics Subject Classification.} 83E50, 53C50, 53C27.}\par
\tableofcontents
\section{Introduction}
\label{sec:intro}

Gran, Gutowski and Papadopoulos \cite[p.~17]{GGP} asked whether a nonmaximal background can have more supersymmetries than Michelson's wave \cite{Michelson} and whether that wave is unique at 26. Uniqueness must concern both the metric and the flux. Even a symmetric plane wave can carry nonparallel flux, as \eqn{56} illustrates.

We work on a smooth oriented and time-oriented Lorentzian spin manifold of dimension eleven. We impose the classical bosonic equations without sources, in the conventions of \eqn{5} and \eqn{6}. Let $N$ be the real dimension of the space of germs of Killing spinors at a point. Evaluation there is injective, so $N\le 32$.

\needspace{5\baselineskip}
\begin{theorem}[Local classification]\label{thm:main}
If $N>24$, then either $N=32$ or $N=26$. In the latter case a local isometry identifies the metric and four-form with those of Michelson's wave given by \eqn{4} and \eqn{42}, up to choice of frame and rescaling of the null coordinate.
\end{theorem}

The maximal solutions are flat spacetime, $\mathrm{AdS}_4\times S^7$, $\mathrm{AdS}_7\times S^4$ and the maximally supersymmetric plane wave, with their standard fluxes and allowed scales \cite{Max}. The strict gap admits a separate proof under weaker hypotheses.

\needspace{5\baselineskip}
\begin{theorem}[Strict gap]\label{thm:gap}
For the Killing equation \eqn{6} with a closed real four-form, more than 26 independent real local solutions imply that the supercovariant connection is locally flat.
\end{theorem}

\subsection{Previous results}
The exclusion of 31 supersymmetries \cite{GGPR} was followed by the result of Gran, Gutowski and Papadopoulos for more than 29 \cite{GGP}. Di Bella, de Graaf and Santi \cite[Theorem~1.2]{DGS} proved rigidity above 26 when the flux has Euclidean support and rank at most six. Theorem~\ref{thm:main} imposes no restriction on the rank or causal type of the support. The flux may vary.

The earlier plane wave analyses of Gauntlett and Hull \cite{GH} and Michelson \cite{Michelson} give important examples. Michelson's search in commuting families already singled out the 26-spinor wave. The unrestricted problem requires an argument for arbitrary transverse three-forms. Blau, Meessen and O'Loughlin \cite{BMO} studied enhanced supersymmetry with time-dependent profiles. Ohta and Sakaguchi \cite{OS} start with a pp-wave and consider nonharmonic extra spinors. Here the existence of a plane wave description in Section~2 follows from a hypothesis on the Ricci tensor at a single point. Philip \cite[\S6.2]{Philip} obtained symmetry of the plane wave metric above 24. We treat the profile and the flux together and derive the transport restrictions used here directly.

Local homogeneity above 24 was proved in \cite{FMP} and above 16 in \cite{FH}. A general algebraic approach uses Killing superalgebras \cite{FS,Santi}. We use spinor currents to control the geometry and then work with the vector spaces of spinors preserved along null geodesics. The direction of the argument matters because supersymmetry can increase in a limit \cite{BFP}.

\subsection{How the proof works}
A plane wave has sixteen standard spinors. Its remaining spinors give a subspace $W$ of a real sixteen-dimensional module $\Sigma$. One extra spinor already determines a rotation of the transverse flux and tidal matrix. If several extra spinors survive, all of them must generate the same two curves. The differences between the resulting rotations are therefore symmetries of both curves. It is this simultaneous requirement, including transport in time, that restricts the possible moving solutions.

The three thresholds enter at different points. For $N>26$ we have $\dim W\ge11$. Compression of the spinor equations to $W$ and a stabiliser calculation exclude moving flux. The constant case then reduces to a frequency count. At $N=26$ the compressed inequality can be an equality. A ten-dimensional exceptional subspace and four additional frequency patterns must be considered. At $N=25$ one has only nine dimensions in $W$. Here triality supplies the missing algebraic constraint.

For the passage back to spacetime, fix a null vector $k$. Its \emph{screen} is the Euclidean space $k^\perp/\R k$. The Penrose limit determines on this screen the restriction of the contraction of the four-form with $k$. Above 26 the restrictions are all decomposable or zero. We prove that the four-form itself is then decomposable or zero, and use the original Killing equation to conclude flatness. At the boundary the screen may also be of Michelson type. The obstruction in \eqn{47} explains why the field equation matters there.

The plane wave calculation in \sect{NW7} also gives a short way to see the importance of transport. In \eqn{55} four extra spinors pass the algebraic test at a single time, which would give 20 in total. Exactly two survive the differential equation. The resulting count is 18.

\section{Pure radiation and the plane wave equations}

\claim{NW1}{From pure radiation to a marked plane wave}

We begin with a weaker supersymmetry bound and a curvature condition. Assume the field equations of Section~\ref{sec:intro}, suppose $N>16$ and require that at one point
\[
                    {\rm Ric}=\ell\otimes\ell,\qquad
                 \ell\ne0,\quad g^{-1}(\ell,\ell)=0 .         \tag{1}\label{eq:1}
\]
We do not posit the existence of a wave
coordinate, a flat transverse metric,
a homogeneous three-form, or a Killing
spinor of a prescribed causal type.
We use the classical field equations
and supersymmetry as given physical input.

Use a real Euclidean nine-space $V$ with
spin space $\Sigma=\R^{16}$, symmetric
Clifford generators $\gamma_i$ satisfying
$\{\gamma_i,\gamma_j\}=2\delta_{ij}$,
volume $\gamma_1\cdots\gamma_9=I$, and
the ordinary invariant spin inner product.
For a spatial three-form $F$, define
\[
 \begin{split}
 T&=\gamma(F)=\sum_{i<j<k} F_{ijk}\gamma_i\gamma_j\gamma_k,
       \qquad S(L)=\tfrac14\sum_{ij}L_{ij}\gamma_i\gamma_j
                                    \quad(L^t=-L),\\
 E_i(\eta)&=\gamma_i\eta,\qquad
 B_i(F,\eta)=b_i(F)\eta,\qquad
                 b_i(F)=\tfrac12(\gamma_i T+3T\gamma_i).
 \end{split}                                                 \tag{2}\label{eq:2}
\]
Here $E,B$ are matrices with nine columns
in $\Sigma$. The spatial matrix convention
is $[S(L),\gamma(x)]=\gamma(Lx)$.

Choose \emph{any} nonzero three-form $F_0$
and any real unit spinor $\eta_0$. At the
initial point put
\[
    R=E^t B,\quad M_0=B^tB,\qquad
    O(u)=e^{uR},\quad
    F(u)=O(u)\cdot F_0,\quad M(u)=O(u) M_0 O(u)^t ,           \tag{3}\label{eq:3}
\]
where $E,B$ use $(F_0,\eta_0)$ and the
three-form transformation rotates every
index using the Euclidean metric. In
particular $R$ is skew. The conclusion is
\[
 \boxed{\begin{aligned}
   g&=2\,du\,dv+|dy|^2-y^t M(u)y\,du^2,\\
   \mathcal F&=6\,du\wedge F(u),\qquad
                   \eta(u)=e^{u S(R)}\eta_0 .
 \end{aligned}}                                                \tag{4}\label{eq:4}
\]
Here $\mathcal F$ is the spacetime four-form
and $\eta$ is the extra spinor modulo the
sixteen standard spinors, in a parallel
transverse frame along the central ray.
Every such pair in \eqn{4} is a solution with at least
seventeen spinors. Conversely all the
specified solutions have this form locally.
The entire construction uses ordinary
matrix operations on $F_0,\eta_0$, with
no algebraic conditions on this pair
besides those just stated. Redundancies
of the data and the exact spin count
are addressed below. There are solutions
with \emph{exactly} seventeen, and that is
the generic count in these marked data.
The statement of genericity is not about
all supergravity solutions or all forms
of matter in a given plane-wave metric.

The analytic and algebraic arguments are
separated below. \S\S\ref{sec:NW2}--\ref{sec:NW3} establish the
geometric reduction, \sect{NW4} gives the
parallel spinor equations, \S\S\ref{sec:NW5}--\ref{sec:NW6} solve
the arbitrary-flux problem, and \S\S\ref{sec:NW7}--\ref{sec:NW8}
give exact count tests and a concrete
example. These claims concern local
backgrounds and their universal wave
extensions. Spin structures and
identifications on further quotients
can reduce the global count. No conclusion
about quantisation of these backgrounds
or the validity of supergravity as a
microscopic theory is assumed or implied.

\sub{Field equations and conventions}

Use the Einstein equation
\[
  {\rm Ric}(X,Y)
      =\tfrac12\langle\iota_X\mathcal F,
                              \iota_Y\mathcal F\rangle
        -\tfrac16|\mathcal F|^2 g(X,Y)                        \tag{5}\label{eq:5}
\]
with the form inner product including the
inverse factorial. Impose $d\mathcal F=0$
and the ordinary four-form equation
$d{*}\mathcal F+\mathcal F\wedge\mathcal F/2=0$,
where reversal of the Chern--Simons sign
will not affect the null case. The Killing
equation in the convention used for the
wave is
\[
       \nabla_X\epsilon=\Omega_X\epsilon,\qquad
  \Omega_X=\tfrac1{288}
     (\Gamma_X{}^{ABCD}-8 X^A\Gamma^{BCD})\mathcal F_{ABCD}, \tag{6}\label{eq:6}
\]
where the first Clifford tensor is
antisymmetrised on all five slots, with
the metric on the contracted $X$ slot.
Equivalently this is
$\Gamma(X)\Gamma(\mathcal F)/12-
\Gamma(\iota_X\mathcal F)/4$.
These are the classical supergravity
inputs. Compare the equations of
Blau, Meessen and O'Loughlin~\cite[eqs.~(3.15)--(3.20)]{BMO}, and
Ohta and Sakaguchi~\cite[eqs.~(2.5)--(2.16)]{OS}. We keep the sign of the
flux and the spatial Clifford volume
together. We use the ordinary Majorana
current identity and homogeneity above
half supersymmetry. For context see
Gauntlett and Pakis~\cite{GP}
and
Figueroa-O'Farrill and Hustler~\cite{FH}.
We recall the parts of these facts that
enter the reduction. We do not use a
classification catalogue as input.

\claim{NW2}{Pure radiation becomes a parallel null direction}

The Majorana pairing is skew and Clifford
multiplication by a vector is skew for
this pairing. Write the real symmetric
current as $g(K,X)=\bar\epsilon\Gamma(X)\epsilon$.
For a spinor solving \eqn{6} this is a Killing
field. In fact the adjoint of a Clifford
$p$-blade for this pairing has sign
$(-1)^{p(p+1)/2}$. The grade five and
three terms of \eqn{6} are
$\Gamma(X^\flat\wedge\mathcal F)/12$ and
$-\Gamma(\iota_X\mathcal F)/6$.
In the derivative of the current, with
both slots $X$, the first gives the
commutator with $\Gamma(X)$ proportional
to the repeated wedge, the second gives
the anticommutator proportional to the
repeated contraction. Both vanish.

These real squares span the tangent space
at each point if the solution space of
\eqn{6} has dimension greater than sixteen.
Evaluation is injective since the equation
is parallel transport for a linear connection.
If a nonzero $X$ annihilates all squares,
the evaluated spinors are a totally
isotropic subspace for the symmetric
bilinear form with matrix $C\Gamma(X)$.
For non-null $X$ the form is nondegenerate
on 32 dimensions, so such a subspace has
dimension at most sixteen. For null $X$
the form is semidefinite of rank sixteen,
as follows immediately from the null
frame below, again a contradiction.
This is the required homogeneity argument.
Thus the algebraic type \eqn{1} at one point
holds locally by the flows of a spanning
set of isometries. It propagates on a
connected region with these spinors. One
can choose $\ell$ smoothly locally, with
only the sign to fix.

Choose null covectors $\ell,n$ with
$\ell\cdot n=1$, let $k=\ell^\sharp$,
$p=n^\sharp$, and use the orthogonal
Euclidean screen of dimension nine.
Decompose
\[
 \mathcal F=\ell\wedge n\wedge a
        +\ell\wedge b+n\wedge c+d_4
\]
with Euclidean forms on that screen.
By \eqn{5},
$0={\rm Ric}(k,k)=|c|^2/2$.
Then
\[
   0={\rm Ric}(k,p)=-|a|^2/3-|d_4|^2/6 .
\]
It follows that $\mathcal F=\ell\wedge b$
and $|b|^2=2$ for this normalisation of
$\ell$. Conversely any nonzero pure
null flux of this form up to scaling
gives \eqn{1}. The vanishing of the Lorentzian
scalar $\mathcal F^2$ alone is a weaker
condition. The same decomposition shows
that starting with a parallel nonzero
null vector in an on-shell solution also
forces pure null flux or zero flux by
${\rm Ric}(k,\cdot)=0$. If the Ricci
tensor vanishes anywhere in the highly
supersymmetric case it vanishes locally
by homogeneity, and the same calculation
gives zero flux. The current frame is then
parallel, giving flat space.

Here is the additional step when only
\eqn{1} is assumed. For every current
\[
                      \ell(\nabla_X K)=0                     \tag{7}\label{eq:7}
\]
at the given point, without taking any
derivative of $\ell$. To check it use
\[
   N=\Gamma(\ell)=\begin{pmatrix}0&I\\0&0\end{pmatrix},
   \qquad \bar N=\Gamma(n)=\begin{pmatrix}0&0\\2I&0\end{pmatrix},
   \qquad
   \Gamma_i=\begin{pmatrix}\gamma_i&0\\0&-\gamma_i\end{pmatrix}.
\]
A Majorana matrix is
$C=\left(\begin{smallmatrix}0&-I\\I&0\end{smallmatrix}\right)$,
up to sign and scale. This rational
choice of null blocks has
$N\bar N+\bar N N=2I$. Thus $C N$ pairs
just the lower components with the
Euclidean spin inner product. For
$\mathcal F=\ell\wedge b$, \eqn{6} is upper
block triangular, with lower diagonal
block $\ell(X)\gamma(b)/12$, which is
skew. Equivalently, for a null coframe
$e^-,e^+,e^i$ with
$\mathcal F=e^-\wedge b$ and $N=\Gamma(e^-)$,
the connection right hand sides on the
dual frame vectors are
\[
     \Omega_+=0,\quad
     \Omega_-=-\tfrac1{12}\Gamma(b)(N\bar N+1),\quad
     \Omega_i=\tfrac1{24}(3\Gamma(b)\Gamma_i+
                                    \Gamma_i\Gamma(b))N .    \tag{8}\label{eq:8}
\]
These follow by the Clifford product rule
in \eqn{6}. They give \eqn{7} by differentiating
the current with a parallel test vector
at the point. Signs for the current or
a constant null-frame rescaling do not
affect the result.

Because $K$ is Killing, it preserves the
Ricci tensor. The nonzero rank-one
factorisation implies $\mathcal L_K\ell=0$.
Using \eqn{7},
\[
             0=(\mathcal L_K\ell)(X)
                 =(\nabla_K\ell)(X)+\ell(\nabla_X K)
                 =(\nabla_K\ell)(X).
\]
Spanning by the currents proves
$\nabla\ell=0$. It is important here that
the Ricci tensor fixes the scale of the
null covector. A recurrent line alone
would not supply this argument.

\claim{NW3}{The transverse metric and connection are forced}

Locally choose a coordinate $u$ with
$du$ a constant multiple of $\ell$,
$v$ along $(du)^\sharp$ and transverse
coordinates $x^i$ constant along that
parallel vector field. The metric and
flux have the form
\[
 \begin{split}
  g&=2du(dv+A_i\,dx^i+H\,du/2)+h_{ij}\,dx^i dx^j,\\
  \mathcal F&=6\,du\wedge F(u,x).
 \end{split}                                                 \tag{9}\label{eq:9}
\]
Here $h$ is positive definite, the metric
coefficients are independent of $v$ by
parallelism, and the same independence
for the spatial representative $F$
follows by closure. Keep the freedom of
constant rescaling of $u$ to express the
solutions of \sect{NW1}. In particular $|F|_h$
is constant by the fixed Ricci scale.

To analyse the screen use an adapted null
coframe with $e^-=du$, a spatial orthonormal
frame for $h$ and $e^+$ the indicated
parenthesis in \eqn{9}. The Levi-Civita
connection fixes $du$ and takes values
in the Lie algebra of spatial rotations
and null translations. In the blocks of
\sect{NW2} the latter act by upper triangular
matrices with zero diagonal (linear
combinations of $\Gamma_i N$). On the
upper submodule $\ker N$ and on its
quotient the remaining action is the
ordinary spin action of the orthogonal
screen connection on
$(du)^\sharp{}^\perp/\R(du)^\sharp$.
By \eqn{8} both the submodule and quotient
inherit connections also for the Killing
equation. The extra diagonal terms are
constant multiples of $du\,\gamma(F)$,
with respective factors $-3/2,1/2$
on the right side.

Let $a$ be the number of independent
solutions taking values in $\ker N$ and
$b$ the dimension of the image of all
solutions in the quotient. The projected
solutions are parallel for their induced
connection and remain independent upon
evaluation. Hence $a+b>16$ and one of
the two screen spinor connections has
at least nine independent parallel
spinors. A nonzero element of
$\mathfrak{so}(9)$ in the spin
representation cannot kill that many.
Indeed put it into four real rotation
blocks and a zero direction. The sixteen
complex spin weights have values
$i(\pm\omega_1\pm\omega_2\pm\omega_3
\pm\omega_4)/2$, once with each choice
of signs. Pair the signs differing on
a nonzero frequency. At most one in
each pair gives zero. This proves the
same real kernel bound. On purely spatial
pairs the extra diagonal connection
terms contribute no curvature, so the
screen curvature there is zero.
The spatial screen connection is exactly
the Levi-Civita connection of $h(u,\cdot)$,
by the metric formula. Thus $h$ is flat
on each slice. We may choose local
$u$-dependent Euclidean coordinates,
for instance by parallel frames based
on a smooth transverse section followed
by integration of the coframe. The
change of coordinates is absorbed into
$A_i,H$.

With $h_{ij}=\delta_{ij}$, closure and
the Maxwell equation give
$d_x F=0$ and $d_x{*}_9 F=0$. Indeed the
spacetime star of $du\wedge F$ is, up
to a fixed sign, $du\wedge{*}_9 F$
in the adapted coframe, and the
Chern--Simons term is zero. Each spatial
coefficient of $F$ is harmonic and its
combined norm is constant. The Euclidean
Laplacian of this norm squared is twice
the sum of the squared spatial gradients.
Thus $F$ depends only on $u$.

In these Euclidean coordinates the screen
connection on the coordinate spatial frame
is zero in spatial directions. Along
$\partial_u$ its matrix is
\[
        C^i{}_j=\tfrac12(\partial_j A_i-\partial_i A_j).
\]
This follows by projecting the ordinary
Christoffel symbol onto the screen.
The mixed curvature of each of the two
spin connections just used is now
$S(\partial_i C)$ up to the order of
the two arguments, since $\partial_i F=0$.
The same nine-spinor test forces $C$
to depend only on $u$. Locally
$A=C(u)x+\nabla_x f$ by the Poincar\'{e}
lemma. Replace $v$ by $v+f$ to remove the
gradient, updating $H$. A rotation
$x=O(u)y$ with $O'=-C O$ removes the
remaining cross term, again changing
$H$ and rotating $F$ by a function of
$u$ only. This obtains a flat screen
with zero cross term. Up to here we have
not assumed $H$ quadratic or prescribed
any evolution of the three-form.

\claim{NW4}{From the extra spinor to an orthonormal frame equation}

We now have
\[
 g=2du\,dv+|dy|^2+H(u,y)du^2,\qquad
               \mathcal F=6du\wedge F(u).
\]
Use \eqn{8} in the rational null frame with
$e^+=dv+Hdu/2$. Write the spinor as
$(\psi,\eta)$ in the two 16-component
blocks. The spin connection along $u$
has additional term
$-\sum_i(\partial_i H)\Gamma_i N/4$,
with no such term in the other directions.
This follows by differentiating $e^+$,
or by (2.4)--(2.8) of Ohta and Sakaguchi.
Equation \eqn{6} is independent of $v$ on
solutions and gives
\[
 \begin{split}
       \partial_i\eta&=0,\qquad \dot\eta=T\eta/2,\\
       \partial_i\psi&=B_i/2,\qquad
       \dot\psi=-3T\psi/2+
                 \tfrac14\sum_i(\partial_i H)\gamma_i\eta .
 \end{split}                                                 \tag{10}\label{eq:10}
\]
Indeed $N$ takes the lower spinor to
an upper one with factor one. With
$\eta=0$ these are sixteen independent
standard solutions for every $H,F$ of this
form. Above half supersymmetry choose
a solution with $\eta\ne0$ and normalise
$|\eta|=1$, possible since $T$ is skew.
The columns $E_i=\gamma_i\eta$ are
orthonormal by the Clifford relation.
Integration in $y$ gives
$\psi=\chi(u)+\sum_i y_i B_i/2$.
The last equation now says that
$\sum_i\partial_i H E_i$ is affine in
the transverse variables. Hence so is
each $\partial_i H$.

Write $H=-y^t M(u)y+2c(u)\cdot y+d(u)$
with $M$ symmetric. The affine terms
can be eliminated locally. Substitute
$y=z+a(u)$ and
$v=w-a'(u)\cdot z+b(u)$. The linear term
vanishes if $a''+M a=c$, and the scalar
term can then be canceled by $2b'$.
These ordinary differential equations
are locally soluble. The spatial flux
in $du\wedge F$ is unchanged, and the
spinor quotient is unaffected by a null
translation of the frame. Use the new
variables and restore the letters $y,v$.
The equation of $\chi$ is just the
standard upper transport in \eqn{10}.
After setting
\[
                         D=\partial_u+3T/2,
\]
the exact remaining system is
\[
             \dot\eta=T\eta/2,\qquad
                        D E=B,\qquad D B=-E M .              \tag{11}\label{eq:11}
\]
The middle equation follows from the
first and the definition of $B$. The
last one is exactly the coefficient of
$y$ in \eqn{10}. Conversely these equations
produce an extra spinor by the same
affine formula. The metric field equation
is $\tr M=18|F|^2$ in this normalisation,
since ${\rm Ric}_{uu}=-\Delta_y H/2$.
The remaining bosonic equations hold
automatically for smooth $F(u)$.

In particular $E^t B=R$ is skew, by
differentiating $E^tE=I$ with the metric
derivative $D$. A second differentiation
gives
\[
               R'=B^tB-M,\qquad
               R'=0,\quad M=B^t B.                           \tag{12}\label{eq:12}
\]
The two sides of the first equality are
skew and symmetric, respectively. Thus
the full restoring matrix of any such
wave is positive semidefinite at each
time. The trace identity is algebraic:
\[
                   \sum_i b_i(F)^t b_i(F)
                                    =18 |F|^2 I .            \tag{13}\label{eq:13}
\]
Here is a direct check. Define
$\mathcal C(A)=\sum_i\gamma_i A\gamma_i$,
now a Clifford contraction. On a pure
$p$-blade it acts by $(-1)^p(9-2p)$.
The square $T^2$ has only scalar and
four-blade components, since distinct
coordinate triples contribute to the
symmetrised cross term only when sharing
one index. Its scalar part is $-|F|^2$.
Expanding the left side of \eqn{13} times
four gives
$-9T^2-3T\mathcal C(T)-3\mathcal C(T)T
-9\mathcal C(T^2)=9(T^2-\mathcal C(T^2))$,
using $\mathcal C(T)=-3T$.
This proves \eqn{13}. In particular
$F\mapsto B(F,\eta)$ is injective for
every fixed unit $\eta$.

\claim{NW5}{Two spin identities for arbitrary initial flux}

We next work entirely at one point.
For $E,B,R$ of \eqn{2}--\eqn{3} put
$P=\eta\eta^t$, $P_E=EE^t$ and
$Q=I-P_E$. For every $F,\eta$ as above,
\[
 \boxed{\displaystyle
      S(R)\eta=T\eta/2,\qquad
             Q\big(S(R)+3T/2\big)Q=0 .}                      \tag{14}\label{eq:14}
\]
In these identities $R$ is already skew
for arbitrary input. Indeed
$E^t B=E^t E(T\eta)/2+3 E^t T E/2$
where $E(w)_i=\gamma_i w$. The symmetric
part of $E^t E(w)$ is
$\langle\eta,w\rangle I$, here zero.

\sub{The spinor projection}

Let $n_i=\eta^t\gamma_i\eta$.
Then $|n|=1$ and $\gamma(n)\eta=\eta$.
To see this, split $\eta=\eta_++\eta_-$
under $\gamma_9$. The two eigenspaces
have dimension eight by anticommutation.
For nonzero $\eta_+$, the eight vectors
$\gamma_i\eta_+$ for $i<9$ are orthogonal
of norm $|\eta_+|$ and fill the negative
space. Hence $\sum_{i<9} n_i^2
=4|\eta_+|^2|\eta_-|^2$, valid also when
$\eta_+=0$, and
$n_9=|\eta_+|^2-|\eta_-|^2$. The unit
length follows. The expectation of the
symmetric involution $\gamma(n)$ is then
one. Applying $\gamma(x)$ for $x\perp n$
to $\eta$ fills its negative eigenspace.
We obtain
\[
         \mathcal C(P)=P_E=P+\tfrac12(I-\gamma(n)),\qquad
         \mathcal C^2(P)=P+5I+3\gamma(n).                    \tag{15}\label{eq:15}
\]

For direct computation of $S(R)\eta$
use the identities
\[
 \begin{split}
    \sum_{ij}\gamma_i\gamma_j P\gamma_i\gamma_j
                              &=18P-\mathcal C^2(P),\\
    \sum_{ij}\gamma_i\gamma_j P\gamma_i T\gamma_j
                              &=2P\mathcal C(T)
                                  -\mathcal C(\mathcal C(P)T).
 \end{split}
\]
Both follow by a single anticommutation.
Insert $R_{ij}=\eta^t\gamma_i b_j(F)\eta$
in the spin representation. Since
$P T\eta=0$,
\[
       8 S(R)\eta=-\mathcal C^2(P)T\eta
                                 -3\mathcal C(P_E T)\eta .
\]
Now $\mathcal C(P T)\eta=-P_E T\eta$
by skewness of $T$, and
$\mathcal C(\gamma(n)T)=2T\gamma(n)-
\gamma(n)\mathcal C(T)$. Using \eqn{15},
\[
             \mathcal C(P_E T)\eta
                             =-(3I+\gamma(n))T\eta .
\]
Thus the right side of the preceding
spin formula is $4T\eta$, giving the
first equation of \eqn{14}.

\sub{The remaining seven-dimensional block}

Let $L$ vary over all real skew spatial
matrices with $S(L)\eta=0$. Then
$S(L)E=E L$ by the spin commutator.
The full Frobenius pairing satisfies
$\langle S(L),S(K)\rangle=2\langle L,K\rangle$
by orthogonality of the two-blades.
The block on $E(V)$ has squared norm
$\|L\|^2$, so the skew block on the
seven-space $Q\Sigma$ has that same
squared norm. It is therefore faithful.
Since the kernel of $L\mapsto S(L)\eta$
has dimension at least $36-15=21$ and
$\dim\mathfrak{so}(7)=21$, these blocks
span every skew endomorphism there.

Put $Z=S(R)+3T/2$. The first equation of
\eqn{14} and rotation covariance give
\[
                          Z E=B+E R.                         \tag{16}\label{eq:16}
\]
Consequently $E^t Z E=2R$. The full
pairing of $Z$ with $S(L)$ for the
above $L$ is $2\langle R,L\rangle$,
since three-blades and two-blades are
trace orthogonal. This is already the
pairing of the two $E(V)$ blocks. There
are no mixed blocks of $S(L)$. It follows
that $Q Z Q$ is orthogonal to every skew
endomorphism of $Q\Sigma$, which proves
the second equation of \eqn{14}. This proof
uses neither a matrix-model square nor
a choice of commuting Clifford monomials
for $F$.

\claim{NW6}{Construction, uniqueness and rotations of the marked data}

Use \eqn{3}, set $U(u)=e^{uS(R)}$ and take
$\eta(u)=U(u)\eta_0$. Then
$T(u)=U(u)T(0)U(u)^{-1}$, and by \eqn{14}
$\dot\eta=T(u)\eta/2$. Both $E$ and $B$
transform by $U$ on the left and $O^t$
on the right. Thus the derivative $D$
of either moving matrix, transported back
to its initial frame, is the action
$C\mapsto Z C-C R$ with $Z$ at the
initial point. By \eqn{16} this gives
$D E=B$. Also
\[
    E^t(Z B-B R)=-B^t B,\qquad
           Q(Z B-B R)=Q Z Q B=0 .                            \tag{17}\label{eq:17}
\]
Indeed $E^t Z=-B^t+R E^t$, and
$Q Z E=Q B$. These identities prove the
last equation of \eqn{11} with exactly the
matrix $M(u)$ of \eqn{3}. By \eqn{13} all the
bosonic equations hold. This proves
existence for unrestricted initial data.

For the converse, once the frame of
\sect{NW4} has been reached the remaining functions
are determined pointwise. The first
equation of \eqn{11} determines $\dot\eta$,
\eqn{12} determines $M$, and the last
equation of \eqn{11} then determines
$b_i(\dot F)\eta$ for every $i$.
By \eqn{13} there is at most one such
$\dot F$. We have just constructed the
solution through every pair of initial
values with $\dot F=R\cdot F$, where the
dot on the right means the infinitesimal
tensor rotation. Hence that identity
holds at each point of every solution.
As $R$ is constant by \eqn{12}, integration
gives \eqn{3}--\eqn{4}, including the stated
spinor. This is a local converse, with
the smooth coefficients extending to
all real $u$ in this gauge. With $u$
affine along a geodesic the transverse
equation is a linear system with smooth
bounded coefficients, and the remaining
coordinate is obtained by integration.
For constant $u$ the geodesic equations
are affine in the transverse and null
coordinates. This gives a complete
wave extension on $\R^{11}$, with no
assertion that an arbitrary given patch
or discrete quotient is that extension.

\sub{What has been parametrised}

Fix an origin for $u$, a central ray,
the scale and sign of $du$, and an
oriented parallel transverse frame there.
Mark an extra spinor through its unit
quotient value, identifying additions
of a standard spinor. In this convention
the data are exactly $F_0,\eta_0$, up to
the spin-frame convention. The tensors
in the form and the first spinor value
recover the data, and \eqn{17} proves
sufficiency. Allowing simultaneous constant
spin rotations gives the orbit problem of
a three-form under the stabiliser of a unit
spinor. Transitivity follows already from
\sect{NW5}. The stabiliser Lie algebra has dimension
21, so the orbit has dimension fifteen,
is open on the sphere and is compact.
The stabiliser is the usual $\Spin(7)$.
For example it fixes $n$ of \eqn{15} and
within $\Spin(8)$ it fixes a unit chiral
spinor. The chiral orthogonal action
has surjective Lie algebra map to
$\mathfrak{so}(8)$ by simplicity and
dimension, hence is a universal double
cover. The preimage of the vector
stabiliser $SO(7)$ is $\Spin(7)$ by
the isomorphism on fundamental groups
of these two orthogonal groups.

Shifting $u$ rotates both data, already
included above. A positive rescaling
$u=c\,\tilde u,\ v=\tilde v/c$ multiplies
$F_0$ by $c$, $M_0$ by $c^2$ and $R$ by
$c$. A quotient spinor can be renormalised
after the corresponding boost. The
identification of signs, disconnected
isometries and orientation reversals is
not built into this marked convention.
On solutions with more spinors, different
markings can give the very same metric
and flux. A finite test for the entire
space of possible markings follows.
The parametrisation does not assert an
irredundant normal form for the general
unmarked orbit.

\claim{NW7}{Counting extra supersymmetries, including the time constraint}

Take any prescribed homogeneous data
$F(u)=e^{uR}\cdot F_0$,
$M(u)=e^{uR}M_0 e^{-uR}$ with $R$ skew
and $M_0$ symmetric. Here $R$ need not
be recovered from a particular spinor.
Use \eqn{2} at zero, and let
\[
 \begin{split}
      W &= T-2S(R),\\
      L_i &= 2b_i(R\cdot F_0)+b_i(F_0)T
                  +3T b_i(F_0)+2\sum_j (M_0)_{ji}\gamma_j .
 \end{split}                                                 \tag{18}\label{eq:18}
\]
Then the exact real count is
\[
         16+\dim\bigcap_{\substack{1\le i\le9\\0\le a<16}}
                                 \ker(L_i W^a).              \tag{19}\label{eq:19}
\]
Indeed, evaluating $2(D B+E M)$ from
\eqn{11} on an arbitrary $\eta$ obeying the
time equation gives $L_i\eta$ at zero.
The nine equations at time $u$ are
transported by the same spin and vector
rotations. The quotient spinor in the
rotating frame is $e^{uW/2}\eta(0)$.
Vanishing throughout an open interval
is equivalent to vanishing of all Taylor
coefficients at the origin by analyticity
in this frame. Cayley--Hamilton reduces
the list to \eqn{19}. One may not generally
replace \eqn{19} by the instantaneous kernel
without checking its evolution.

For \eqn{3} the marked input lies in the
kernel of every $L_i$ and of $W$.
Furthermore, an example with joint
instantaneous kernel dimension one
proves genericity of exactly seventeen
in this parameter space. Indeed
the entries of the stack of $L_i$ are
polynomial in $F_0,\eta_0$ and a nonzero
minor of order fifteen has a zero set
with empty interior and measure zero
on the connected real analytic parameter
manifold. Outside that zero set the
kernel is one-dimensional and preserved
since it contains the marked spinor.
The same argument at a fixed marked
spinor follows by transitivity. The
example below supplies this minor also
for \eqn{3}: it suffices either to check
\eqn{3} on the example or to observe that
the instantaneous equations of a given
parallel wave use only $F,\dot F,M$ at
the point, which are unchanged by
reconstructing any of its markings in
\sect{NW6}.

\claim{NW8}{A nonsymmetric wave with exactly seventeen real supercharges}

Take, in the parallel frame conventions
of \eqn{18},
\[
 \begin{split}
       F_0&=-e^{379}+e^{578},\\
       R_{15}&=-1,\quad R_{26}=1,\quad
           R_{37}=-2,\quad R_{48}=1,\quad R_{69}=1,\\
       M_0&=\diag(2,2,5,2,5,2,8,5,5)
                           -3(e_2 e_9^t+e_9 e_2^t).
 \end{split}                                                 \tag{20}\label{eq:20}
\]
The listed rotation entries determine
the skew matrix, all unlisted independent
entries zero. Use \eqn{4} with the tensors
rotated by $e^{uR}$. Here $\tr M_0=36$
as required by \eqn{13}. In fact $M_0$ is
positive definite, as the nontrivial
block has determinant one and positive
trace. Since $[R,M_0]\ne0$, the derivative
of the null tidal curvature along the
central affinely parametrised geodesic
in the parallel frame is nonzero. This
is not a locally symmetric metric.

There is a short, representation-independent
count certificate. Put
\[
       A=\gamma_{1234},\quad B=\gamma_{1256},\quad
       C=\gamma_{2358},\qquad D=\gamma_9 .
\]
These letters refer only to this count.
They are commuting symmetric involutions,
with $ABC=-\gamma_{2468}$. The only
scalar term in the product
\[
                  P_*=(I-D)(I-A)(I-B)(I-C)/16
\]
is $I/16$. Every other term has zero
trace since it is a proper nonempty
Clifford monomial. Hence this is a rank
one projection, independent of the
chosen real spin basis. For the $L_i,W$
of \eqn{18} one finds
\[
 \begin{split}
   \tfrac1{144}\sum_i L_i^t L_i
          &=8I+4D+A+B+C+ABC,\\
         W&=\gamma_{15}-\gamma_{26}+2\gamma_{37}
               -\gamma_{48}-\gamma_{69}
                            -\gamma_{379}+\gamma_{578},\\
         W P_*&=0 .
 \end{split}                                                 \tag{21}\label{eq:21}
\]
The first line is positive, with zero
possible only for all four signs negative.
Thus \eqn{19} gives exactly one extra real
spinor, also after imposing transport.
The two identities involving the projector
or the Gram matrix can be checked using
the following finite product rules.
They are supplied to make the certificate
reproducible without constructing
a $32$-dimensional spin representation.

For an increasing index list $I$ denote
the corresponding blade by $e_I$. Multiply
by
\[
 e_I e_J=(-1)^{\#\{(i,j)\in I\times J:i>j\}}
                                   e_{I\triangle J},\qquad
 e_I^t=(-1)^{|I|(|I|-1)/2}e_I .
\]
Reduce lengths above four by
$e_1\cdots e_9=I_{16}$. Start with
$T=-e_{379}+e_{578}$ and $\phi=W-T$.
To form each row of \eqn{18} set
\[
 \begin{split}
    b_i&=(e_i T+3T e_i)/2,\qquad
    d_i=-\big(e_i[\phi,T]+3[\phi,T] e_i\big)/2,\\
    L_i&=d_i+b_i T+3T b_i+2\sum_j(M_0)_{ji}e_j .
 \end{split}
\]
Here $d_i=2b_i(R\cdot F_0)$ since
$S(R)=-\phi/2$. Multiply and collect as
above. As a check on signs, for
$G_*=\sum L_i^t L_i/576$ the traces of
powers one through five are
$32,84,248,780,2552$. The eigenvalues
$0,1,2,3,4$ have multiplicities
$1,6,2,6,1$. These also follow by
enumerating the four independent signs.
The Clifford coefficient computation,
the projector and negative controls
are supplied in the companion
\texttt{killing\_clifford.py}.
The test uses arbitrary-size integers and
rational numbers. It does not round a
small singular value to zero.

In the notation of Blau, Meessen and O'Loughlin~\cite{BMO},
$f=-R$, $A_{\rm stat}=-M_0-f^2$,
$\xi=6F_0$. The stationary variable
is $x=e^{u f}y$, which cancels the
mixed term in (3.12) there.
This distinction fixes the signs in
the parallel transport derivative.

\sub{A criterion in terms of the Ricci tensor}

In Lorentzian signature an
on-shell solution has
$\mathrm{Ric}_{ab}\mathrm{Ric}^{ab}=0$
if and only if its Ricci tensor is zero
or of the form \eqn{1}. Indeed the null
energy condition follows from \eqn{5}, since
the norm of a form contracted with a
null vector is nonnegative in its
annihilator. For a real symmetric tensor
with this condition write its time-time
entry as $\rho$, mixed entries as a
spatial vector of length $j$ rotated to
axis one, and spatial block as $S$.
The two null tests give
$\rho+S_{11}\ge2j$. Its Lorentzian
squared contraction is at least
\[
      \rho^2-2j^2+S_{11}^2
        \ \ge\ \tfrac12(\rho+S_{11})^2-2j^2
        \ \ge\ 0 .
\]
Equality requires all other spatial
entries zero and $\rho=S_{11}=j$.
This proves the assertion and supplies
a scalar test for the whole branch. To
avoid confusion, a zero scalar curvature
alone would not be this test.

\section{The strict gap above 26}

\claim{SG1}{The gap theorem and the extra spinor space}

In the physical setting of \sect{NW1} drop
the Ricci-type hypothesis altogether.
Let $N$ count the dimension of the full
space of real local solution germs of
the Killing equation. The assertion of Theorem~\ref{thm:gap} is
\[
             \boxed{\qquad N>26\ \Longrightarrow\ N=32.\qquad}      \tag{22}\label{eq:22}
\]
Equivalently the supercovariant connection
is flat on a sufficiently small patch.
A known solution has $N=26$. Thus the bound is sharp. We postpone the classification at equality to Section~\ref{sec:boundary}.
The statement concerns the classical
equations, with no higher derivative
or quantum correction. The conclusion
is local even if the hypothesis is
supplied by global spinors. The claim
does not count parallel sections on a
nontrivial quotient or establish a gap
for that global count.

In fact the argument uses the Killing
equation \eqn{6} with a closed real four-form
and does not need to impose the rest
of the field equations separately. Use
spacetime Clifford square $+g$, the
convention of \sect{NW2} for the Majorana
pairing, and write $G$ for the spacetime
four-form in this argument. In operator
products \eqn{6} reads
\[
        \Omega_X=\frac{3\Gamma(G)\Gamma(X)-
                       \Gamma(X)\Gamma(G)}{24}.
\]
The opposite convention is obtained by
$G\mapsto-G$, preserving closure and
all ranks used below. The opposite sign
of the irreducible Clifford volume also
causes no change to the argument. One
can reverse the sign of all vector
generators and of $G$ together. No
choice of a timelike or null orbit
of a Killing spinor is made.

\sub{Reduction to plane waves}

Prove the assertion first for general
smooth plane waves with a null four-form
whose coefficients can vary along the ray.
This part starts directly at \eqn{8}, \eqn{10}--\eqn{12}
and the algebra of \S\S\ref{sec:NW4}--\ref{sec:NW7}. It requires
neither \eqn{1} as an assumption on the
original spacetime nor the geometric
reduction in \S\S\ref{sec:NW2}--\ref{sec:NW3}. The projection
calculation of \sect{NW5} and uniqueness in \sect{NW6}
are important for keeping the rotating
profiles in the proof. \sect{NW8} is a check
outside the range in \eqn{22}.

\S\S\ref{sec:SG2}--\ref{sec:SG3} establish two rigidity statements
for large spinor subspaces, including
the time-independent flux branch.
\S\S\ref{sec:SG4}--\ref{sec:SG5} rule out a fixed spatial direction
for the rotations arising from differences
of markings. \S\S\ref{sec:SG6}--\ref{sec:SG9} deal with the remaining
possible moving flux by decomposing the
nine spatial dimensions under commuting
rotations. \S\S\ref{sec:SG10}--\ref{sec:SG12} use every null direction
to pass back to arbitrary geometries.
The last step detects a \emph{simple}
four-form, meaning an exterior product
of four real one-forms, or zero. It does
not infer maximality from a count in a
single limiting geometry.

\claim{SG2}{The compressed spinor equations}

For the moment take a wave in the form
\eqn{4}, initially with arbitrary smooth
$F(u)$ and symmetric $M(u)$ in place
of the orbits. From now on $W=W(u)$
denotes the real space of all values of
the lower components of solutions at
time $u$, superseding the matrix letter
in \eqn{18}. Let
\[
     r=\dim W=N-16\ge11,\quad
     U=W^\perp,\quad k=\dim U\le5,\quad
     P=\operatorname{proj}_W .
\]
By \eqn{10}--\eqn{11} the dimension is constant,
and $W(u)$ moves by $\eta'=T\eta/2$.
In a small common interval the $r$
independent initial data extend by that
equation. For any nonzero quotient solution
\sect{NW6} already gives an analytic orbit,
so extension of the simultaneous
linear constraints to a connected
interval is unambiguous. At a fixed
time let $T=\gamma(F)$, $\Delta=\dot T$.
Twice the operator $L_i$ of \eqn{18} is
\[
 {\cal L}_i=
 9T^2\gamma_i+6T\gamma_i T+\gamma_i T^2+
       2\gamma_i\Delta+6\Delta\gamma_i+4\sum_j M_{ji}\gamma_j .
                                                               \tag{23}\label{eq:23}
\]
Here the dot is in the parallel frame,
and the formula also follows by direct
differentiation of \eqn{11}. In particular
${\cal L}_i P=0$. We use the entire
space of initial data, without asserting
that the common kernel of \eqn{23} at one
time is invariant.

\sub{Symmetric compressions}

If $Y:W\to\Sigma$ and every form
$\langle\gamma_i w,Yv\rangle$ is
symmetric on $W$, then $Y$ is a scalar
multiple of the inclusion. Subtract
a scalar inclusion and extend by zero
on $U$ to give a traceless $Z=ZP$.
By hypothesis $P\gamma_i Z$ is
symmetric. Using the Frobenius norm,
\[
  (9-k)\|Z\|^2\ \le\
  \sum_i\|P\gamma_i Z\|^2
       =\sum_i\tr(\gamma_i Z\gamma_i Z)
       \ \le\ 3\|Z\|^2 .                                      \tag{24}\label{eq:24}
\]
For the first inequality, for each
column $z$ of $Z$ the nine $\gamma_i z$
are orthogonal of norm $|z|$. Projection
onto $U$ removes total squared length
at most $k|z|^2$. The equality uses
symmetry, cyclic trace and $ZP=Z$.
For the last inequality the real
Clifford monomials of degrees zero to
four form an orthogonal basis of the
256-dimensional endomorphism space.
Distinct products have zero trace by
conjugation with one generator. The
eigenvalues for the trace form relative
to the Frobenius form, on the four
nonscalar degrees in order, are
$-7,-5,3,1$ by multiplying the contraction
eigenvalue in \sect{NW4} by the transpose sign.
Since $9-k\ge4$, $Z=0$.

The skew difference of \eqn{23} with its
transpose is $8((T^2+\Delta)\gamma_i-
\gamma_i(T^2-\Delta))$. Its compression
vanishes. Apply \eqn{24} to
$Y=(T^2-\Delta)|_W$. Taking the
symmetric and skew parts on $W$ gives
\[
  \boxed{\ (T^2-\Delta)w=-a^2w,\quad
         \langle Tw,Tv\rangle=a^2\langle w,v\rangle,\quad
               P\Delta P=0\quad(w,v\in W)\ }                 \tag{25}\label{eq:25}
\]
for some $a\ge0$. The first identity
takes values in $\Sigma$, with no left
projection. This distinction matters
when the flux moves.

\sub{Positivity at nonzero flux}

If $Tw=0$ for any nonzero $w\in W$,
\eqn{25} gives $a=0$, $TW=\Delta W=0$.
Diagonalise $M$ at the point, with
entries $p_i$. By \eqn{23},
\[
       (9T^2+6\Delta)\gamma_i v=-4p_i\gamma_i v
                                      \qquad(v\in W).
\]
The $\gamma_i W$ meet pairwise by
dimension and span $\Sigma$. A nonzero
vector perpendicular to their span
would have nine orthogonal nonzero
Clifford images in $U$. Thus the $p_i$
are all equal and the operator on the
left is scalar. Its skew part vanishes,
and $T^2$ is scalar, hence zero since
$TW=0$. Thus $T=0$, $M=0$. The orbit
equation then gives the flat wave.

By \eqn{12} $M$ is positive semidefinite.
If a unit $v$ has zero quadratic value,
$b_v=(\gamma_v T+3T\gamma_v)/2$ kills $W$.
Hence the skew operator
$K_v=\gamma_v b_v=(T+3\gamma_v T\gamma_v)/2$
has rank at most four, by even rank and
$k\le5$. Inverting the linear combination,
$T=(-K_v+3\gamma_v K_v\gamma_v)/4$ has
rank at most eight and kills a nonzero
member of $W$. This is the preceding flat
case. We may assume $F\ne0$, $a>0$
and $M>0$ in the rest of the wave proof.

\claim{SG3}{Static flux, including arbitrary spatial three-forms}

Suppose $F$ is constant in the parallel
frame. Then $M$ is constant. Indeed
$W(u)$ and $W(v)$ meet nontrivially
for any two times. A common unit member
computes the same $B^tB$ at both times.
The time-independent equation now makes
$W$ invariant under $T$. For instance,
\eqn{23} on $e^{uT/2}w$ is equivalent to
vanishing of ${\cal L}_iT^j w$ for
all $j\ge0$. Thus $T^2=-a^2 I$ on
$W$, and $r$ is even in the nonflat
case. In particular $k\le4$.

Diagonalise $M$ with entries $p_i$.
Use the complexification, and take
$w\in W_{\C}$ with $Tw=iaw$. By \eqn{23}
\[
             ((3T+iaI)^2+4p_i I)\gamma_i w=0 .              \tag{26}\label{eq:26}
\]
A nonzero projection of $\gamma_i w$
to a $T$-eigenspace of frequency $\sigma$,
meaning eigenvalue $i\sigma$, requires
$(3\sigma+a)^2=4p_i$. Use conjugation
for initial frequency $-a$. For every
$i$, $\gamma_i W$ meets $W$ nontrivially.
There must therefore be a transition
between frequencies of absolute value
$a$. This gives $p_i=a^2$ or $4a^2$.
The two lists of allowed absolute
frequencies of the images are, respectively,
$\{a,a/3\}$ and $\{a,5a/3\}$. Since the
images span, these exhaust $\Sigma$.

Let $s$ be the number of entries
$4a^2$, and $n_1,n_5$ the real
multiplicities of the exceptional
absolute frequencies $a/3,5a/3$.
They are even with $n_1+n_5\le4$.
Taking traces of $-T^2$ and of $M$
using \eqn{13} gives
\[
  (9+3s)a^2=18 |F|^2
     =\frac{18a^2}{16}
            \left(16-\frac89 n_1+\frac{16}9 n_5\right),
  \qquad 3s=9-n_1+2n_5 .                                     \tag{27}\label{eq:27}
\]
The allowed nonzero pairs
$(2,0),(4,0),(0,2),(0,4),(2,2)$
all violate divisibility by three.
Thus $s=3$ and $T^2=-a^2 I$ everywhere.

For each of the six low axes \eqn{26}
now sends a spinor of frequency $a$
to one of frequency $-a$, and conversely.
Thus $\{\gamma_i,T\}=2\gamma(\iota_iF)$
kills $W$. A nonzero bivector kills
at most eight spinors by the independent
spin-weight signs in \sect{NW3}. All those
contractions vanish, so $F$ is a volume
multiple on the three high axes.
Conversely for that simple flux and the
indicated $M$, $T$ commutes with the
three high generators and anticommutes
with the six others. Substitution makes
every operator \eqn{23} zero, so all sixteen
quotient spinors occur. This proves
maximality in the static branch with no
choice of commuting triples in the input.

\sub{An alternative to \eqn{24} in this branch}

The compression
lemma in \sect{SG2} is needed in the moving-flux
proof below. For an independent check of
the static step, first use the $T$-invariance
of $W$ and the transition formula without
assuming a single absolute frequency on
$W$. Between two frequencies $\sigma,\tau$
in $W$ the rule gives
$(3\sigma+\tau)^2=(3\tau+\sigma)^2$
whenever a Clifford matrix element is
nonzero, by self-adjointness. Thus
different real absolute-frequency blocks
pair to zero under every $\gamma_i$.
If unit $v,w$ lie in different blocks,
\eqn{15} says $\gamma(n_v)w=w$, hence
$n_w=n_v$. In the presence of two or
more blocks, compare each vector in
one block to a fixed vector in another.
They all belong to the same eight-space,
impossible by dimension. Thus there is
only one absolute frequency on $W$.
The zero case uses the direct intersection
argument of \sect{SG2} with $\Delta=0$.

\claim{SG4}{Rotations common to the full solution}

We turn to the possible moving flux.
All unlabelled spinor spaces and
operators are evaluated at zero. Retain
$r\ge11$ and $F\ne0$. For arbitrary
$w\in W$ use the homogeneous quadratic
matrix
\[
       R(w)_{ij}=\langle\gamma_i w,b_j w\rangle,
             \qquad R_0=\text{mean of }R(w)
                       \text{ over the unit sphere of }W .
\]
The same curve $F(u),M(u)$ is generated
by every $R(w)$ for unit $w$. This
follows from \sect{NW6} for each marking of
the given solution. In particular each
difference of such rotations belongs to
the compact Lie algebra
\[
 \mathfrak h=\{L\in\mathfrak{so}(9):
        L\cdot F(u)=0,\ [L,M(u)]=0
                         \text{ for every }u\}.               \tag{28}\label{eq:28}
\]
Indeed differentiate the two orbit
formulas at every time, using the
constant generators. Every element
of this algebra preserves $W$ in the
spin representation, since its constant
rotation preserves the whole system \eqn{11}.
A stabiliser just at the origin would
not justify this step. Equivariance
of $R$ and invariance of the unit sphere
under this action give
\[
 \begin{split}
   [R_0,\mathfrak h]&=0,\qquad
     q(w)=R(w)-\langle w,w\rangle R_0\in\mathfrak h,\\
   S(q(w))w&=\langle w,w\rangle
                        \big(T/2-S(R_0)\big)w,\qquad
                    \dot F(u)=R_0\cdot F(u).
 \end{split}                                                  \tag{29}\label{eq:29}
\]
Use \eqn{14} for the second line. Only the
identity on $W$ is required. The polynomial
identity extends to $W_\C$ with bilinear
inner product. Equations \eqn{28}--\eqn{29}
are the relevant form of the isotropy
constraint.

\sub{A second rigidity property of large spinor spaces}

Let $A:W\to\Sigma$ be real linear. Then
\[
       \langle\gamma_x w,A w\rangle=0
          \quad(x\in V,\ w\in W)
            \quad\Longrightarrow\quad A=0 .                   \tag{30}\label{eq:30}
\]
Here is a proof by the two half-spin
spaces. Choose a unit $n\in V$ for
which neither $n$ nor $-n$ is a
vector $n_z$ of \eqn{15} for any unit
$z\in U$. This is possible since the
smooth image of a sphere of dimension
at most four has zero eight-dimensional
measure, and is immediate for $U=0$.
Write $\Sigma=S_+\oplus S_-$ for the
eigenspaces of $\gamma_n$. Then $W$
projects onto both eight-spaces, since a
missing direction would belong to $U$
and have vector $n$ or $-n$. The two
intersections $W\cap S_\pm$ each have
dimension at least three.

On either intersection $A$ takes values
in the same half. Indeed for nonzero $x$
in one half, $\gamma_y x$ for $y\perp n$
fills the opposite half. Hence $A$
descends to two linear maps
$A_\pm:S_\pm\to S_\pm$ with
$A(x,y)=(A_+x,A_-y)$ on $W$. For
$x\in S_+$ define $L_x:S_-\to n^\perp$
by
\[
                  \langle L_x y,v\rangle
                          =\langle\gamma_v x,y\rangle .
\]
For unit $x$ this is an isometry by
the same basis property. Polarise
\eqn{30} between a unit $(x,0)\in W$
and arbitrary $(x',y)\in W$, using
surjectivity of the second projection.
This gives
\[
             -A_-=L_x^t L_{A_+ x},\qquad x\perp A_+x .        \tag{31}\label{eq:31}
\]
The last orthogonality uses $\gamma_n$.

The symmetric off-diagonal matrices with
blocks $L_x,L_x^t$ are a Clifford action
of $S_+$ on $S_-\oplus n^\perp$, by
the isometry identity and polarisation.
On $S_-$ the map from two-blades
$x\wedge x'$ to the antisymmetrised
$L_x^t L_{x'}$ is injective. This is
one half-spin action of $\mathfrak{so}(8)$,
nonzero and faithful by simplicity.
Equivalently, in an orthonormal basis
the 28 such products are orthogonal
by trace, conjugating a nonscalar even
product of degree at most four by an
even Clifford word reversing its sign.
Consequently the fixed matrix in \eqn{31}
corresponds to the same two-blade
$x\wedge A_+x$ for every such unit $x$.
A nonzero simple two-blade cannot contain
three independent vectors in its support.
Thus $A_-=0$ and the exchanged argument
gives $A_+=0$. This proves \eqn{30}. 

In particular if $v$ is fixed by
$\mathfrak h$, then $R(w)v=R_0v$
for every unit $w$ and hence
\[
                  b_v|_W=\gamma_{R_0 v}|_W .                  \tag{32}\label{eq:32}
\]
Apply \eqn{30} to the difference, using
$\langle\gamma_x w,\gamma_y w\rangle
=\langle x,y\rangle |w|^2$.
If $q$ in \eqn{29} vanishes identically,
the same assertion applies to every
$v$ whether fixed or not. In that
case the kernel of the odd-dimensional
skew matrix $R_0$ immediately contradicts
positivity of $M$.

\claim{SG5}{The stabiliser cannot fix a spatial direction}

Let $V^{\mathfrak h}$ be the space
of vectors fixed by \eqn{28}. It is
$R_0$-invariant by \eqn{29}. By \eqn{32} and
positivity of $M$, $R_0$ has no kernel
there. If this space were nonzero it
would contain an orthonormal pair
$e_1,e_2$ with $R_0 e_1=\rho e_2$ and
$R_0 e_2=-\rho e_1$, $\rho>0$.
Rescale the initial $T,R_0$ by $1/\rho$
and $M$ by $1/\rho^2$, preserving the
relations used below, and use $\rho=1$.

Write $J=\gamma_1\gamma_2$.
By \eqn{32}, both
\[
              K_j-J,\qquad K_j=\gamma_j b_j
                    \quad (j=1,2)
\]
are skew and kill $W$, hence have
image in $U$. For clarity decompose
$T=T_0+T_{[1]}+T_{[2]}+T_2$ according
as the blade contains neither index
of this pair, just the named one, or
both. On each triple $K_j$ multiplies the
coefficient by $2$ if that triple
contains $j$, and by $-1$ otherwise.
Write $T_1=T_{[1]}+T_{[2]}$. Thus
\[
 \begin{split}
 K&=(K_1+K_2)/2-J=C+\tfrac12 T_1,\quad
                      C=-T_0+2T_2-J,\\
 B&=(K_1-K_2)/3=T_{[1]}-T_{[2]}
                            =\gamma_1 T_1\gamma_1 .
 \end{split}                                                  \tag{33}\label{eq:33}
\]
$C$ commutes with $J$ while $B,T_1$
anticommute. The $T_1/2$ term is
essential. Indeed $K_1$ and $K_2$ have multipliers $2$ and $-1$
on $T_{[1]}$, in the opposite order on $T_{[2]}$.
Their mean has multiplier $1/2$ on both.
Both $K$ and $B$ are supported on $U$,
meaning they vanish on $W$ and take
values in $U$ by skewness. This does
\emph{not} initially follow for $C$ or
$T_1$ individually.

\sub{The constraint from a single spinor}

The argument works whenever $r>8$ and both \eqn{25} and \eqn{32} hold.
Choose a real unit $z\in W$ with
$\gamma_1 z=z$, possible by dimension.
Since $Bz=0$, \eqn{33} gives $T_1 z=0$.
Then $Kz=0$ says
$(-T_0+2T_2-J)z=0$. Of these three
terms only $T_2$ commutes with
$\gamma_1$, and the other two
anticommute. Taking the positive
component gives $T_2 z=0$.
But $T_2=J\gamma_v$ for a transverse
vector $v$, so $T_2=0$.

The mean on $W$ now yields
\[
           T w=-Jw+\tfrac32 T_1 w,\qquad
      |Tw|^2=|w|^2+\tfrac94|T_1 w|^2
            \qquad(w\in W).
\]
The cross term vanishes because $J$
and $T_1$ are skew and anticommute.
At $z$ this gives $a=1$ in \eqn{25}, so
$T_1 W=0$. Combining with $B W=0$
forces both $T_{[1]}$ and $T_{[2]}$
to kill $W$. Each is a Clifford unit
times a bivector. By the eight-kernel
bound both are zero. This gives
$T=T_0$ with $Tw=-Jw$ on $W$.

Use complex coordinates identifying
$J=i$ and $\gamma_1$ with complex
conjugation. Indeed $\gamma_1$ is
an orthogonal antilinear involution,
so its fixed real space supplies an
orthonormal basis. Then $\gamma_2=\gamma_1J$,
and for $j\ge3$ the generators are
$\gamma_j=i\tau_j$, with real
skew $\tau_j$ satisfying
$\tau_j\tau_k+\tau_k\tau_j=-2\delta_{jk}$.
This follows by commuting with $J$,
anticommuting with $\gamma_1$ and
taking adjoints. In particular $T_0=iH$
with $H$ real symmetric traceless.
Its trace is zero since a transverse
triple of the $\tau_j$ changes sign
by conjugation with a remaining
generator.

We have proved $T=iH$ with $H=-I$
on $W$. For any $j\ge3$ take a unit
$w\in W$ with $\gamma_j w\in W$,
possible by dimension. Since $\gamma_j$
commutes with $J$, $b_j w=-2J\gamma_j w$.
Hence $M_{jj}=4$ by \eqn{12}, whereas
$M_{11}=M_{22}=1$ by \eqn{32}. The trace
identities give
\[
      \tr_{\C}H^2=8|F|^2=8\cdot30/18=40/3 .
\]
But $H$ is traceless and at least six
of its eight eigenvalues are $-1$,
since $W$ has real dimension at least
eleven. The remaining two eigenvalues
must sum to six even if one of them
also equals $-1$, giving
$\tr H^2\ge6+36/2=24$. This contradiction
proves $V^{\mathfrak h}=0$.

\sub{The antilinear block}

Here is a separate check under the original
hypothesis $r\ge11$, starting back at \eqn{33}
before using any of the vanishing results.
The map $B$ has the form $v\mapsto D\bar v$
with $D$ a complex linear combination
of the skew $\tau_j\tau_k$, $3\le j<k\le9$.
Its complex image $L$ lies in
$U_c=U\cap JU$ and therefore has
dimension at most two. If nonzero,
it has dimension two by skewness of
$D$, and is totally isotropic for the
complex \emph{bilinear} form $x^t y$.
Indeed if $x\in L$ has $x^t x\ne0$,
the rank-two skew matrix can be written
$D=xy^t-yx^t$ for some $y$ independent
of $x$, by the two-blade description.
Trace orthogonality to every $\tau_j$
says $y$ is orthogonal to the seven
$\tau_j x$. Those span $x^\perp$
since their Gram matrix is $(x^t x)I$,
a contradiction. Polarisation proves
total isotropy. Thus $L$ is orthogonal
to $\bar L$ in the Hermitian sense.
By \eqn{33} the image of $T_1$ is $\bar L$.

If $L\ne0$, compress the real skew
operator $K$ to the Hermitian complement
of $L$. This is its real orthogonal
complement as $L$ is complex. The
compression is supported in
$U\cap L^\perp$, of real dimension
$k-4\le1$, so vanishes. On the other
hand the projection commutes with
$J$, so the antilinear part of this
compression is the compression of
$T_1/2$. It is all of $T_1/2$ on
$L^\perp$, as $T_1$ is skew with
image $\bar L\subset L^\perp$.
This is a contradiction. Thus
$B=T_1=0$.

The mean $K=C$ is now complex linear
and has image in $U_c$, of complex
dimension at most two. Its real
matrix part $2T_2= -2\tau_v$ has real rank at
most four, whereas a nonzero $\tau_v$
is invertible. Thus $T_2=0$.

\claim{SG6}{A short list for a moving invariant three-form}

Here $V$ is Euclidean of dimension nine,
$\mathfrak h\subset\mathfrak{so}(V)$
has no common fixed vector,
$F$ is $\mathfrak h$-invariant, $R_0$
commutes with $\mathfrak h$, and
$R_0\cdot F\ne0$. The following list
uses just these hypotheses. Identify
modules up to orthogonal equivalence
and use Lie algebras, ignoring discrete
ineffective factors.

\begin{enumerate}
\item[(a)] For an orthogonal splitting
$V=X^3\oplus Y^6$, $F$ is the sum
of a real multiple of the volume on
$X$ and the real part of a complex
volume on $Y$ for some orthogonal
complex structure, the latter nonzero.
The superscripts denote dimensions.
\item[(b)] The algebra is
$\mathfrak{su}(2)\oplus\mathfrak u(1)$.
It acts by the adjoint on a three-space,
the complex doublet on a complex
two-space and a character on a complex
line. The central charges on these
last two are $1,2$ up to scaling
and conjugating the line.
\item[(c)] A single $\mathfrak{so}(3)$
acts by its vector on each of three
copies of $\R^3$.
\item[(d)] Two independent copies of
$\mathfrak{so}(3)$ act, the first on
one vector copy, the second on the
other two simultaneously.
\end{enumerate}

In (b)--(d) only the action is specified.
We need no parametrisation of all its
invariant three-forms. To prove the list
let $\mathfrak t$ be the real span of
$R_0$ and the centre of $\mathfrak h$.
These are commuting skew matrices.
Simultaneous diagonalisation gives
\[
 V_\C = X_\C\oplus Y\oplus\bar Y,\qquad
 X=\ker\mathfrak t,\quad
       \dim_{\R}X=9-2m,\quad m=\dim_{\C} Y .                  \tag{34}\label{eq:34}
\]
For each pair of opposite nonzero
weights choose one for $Y$. Its weight
space is invariant under $\mathfrak h$.
Resolve such spaces further into complex
irreducibles, keeping their weights.
Real $X$ has odd dimension. A single
line would be fixed, so $1\le m\le3$.
The lower bound uses the assumption
of actual motion. The centre acts
trivially on $X$, hence the semisimple
part has no fixed vector there.
A complex one-dimensional constituent
of $Y$ has a nonzero character on the
centre, since otherwise its real plane
would be fixed. We look for invariant
three-blades or their linear combinations
with some nonzero $\mathfrak t$ weight.
All tensors may be treated contravariantly
by the metric. Weight zero terms must
also be retained in the full $F$.

\sub{The smaller moving spaces}

For $m=1$ the mixed terms using one
complex character or its conjugate
are forbidden by the centre. Two
such slots cannot pair with $X$
because they are trivial for the
semisimple part. There is no moving
term. For $m=2$, $X$ is an irreducible
real five-space. Indeed the semisimple
part permits neither a nontrivial
orthogonal two-dimensional representation
nor a line without a fixed vector. If
$Y$ is a sum of characters, one outside
slot is forbidden by the centre.
Two cannot pair with $X$ since they
are semisimple singlets. A triple
on the two real planes is
their volume on one plane times a
vector on the other, so it is not
invariant.

If instead $Y$ is an irreducible complex
doublet, a simple ideal acts on it as
$\mathfrak{su}(2)$, since every proper
Lie subalgebra of $\mathfrak{su}(2)$
is abelian. The element $-1$ in the
simply connected group of this ideal
acts by a scalar on $X$ because it is
a central involution on an irreducible
real module. It acts trivially on
$\Lambda^2 X$ and by $-1$ on $Y,\bar Y$.
This excludes a single such slot or
three. The only moving two-slot terms
are in the determinant and its conjugate,
trivial for the semisimple part and
unable to pair with $X$. This proves
$m=3$ is necessary.

\sub{The fixed three-space of the commuting family}

Now $\dim X=3$, so the image of the
semisimple part there is
$\mathfrak{so}(3)$. Denote the simple
ideal acting on it by $\mathfrak s$.
The other ideals kill $X$. We consider
the three partitions of $m=3$.

\emph{Three characters.} There are no
mixed terms because $X$ and $\Lambda^2 X$
are nontrivial irreducibles of
$\mathfrak s$. A triple on the complex
lines and their conjugates cannot use
a conjugate pair as the remaining
character is nonzero on the centre.
For the three characters $\chi_j$
one needs $\sum_j\epsilon_j\chi_j=0$
with $\epsilon_j=\pm1$. Two such choices
differing by more than simultaneous
sign reversal would, after overall sign
choice, differ in just one slot and
force a zero character. Thus only a
complex volume and its conjugate are
available. Conjugate the relevant
lines to get (a), retaining a possible
volume on $X$.

\emph{A doublet and a line.} Write
$Y=D\oplus L$ with central characters
$\chi,\lambda$, where $\lambda\ne0$.
Let $\mathfrak s'$ be the ideal acting
on $D$ as the defining doublet.
No single slot can match $\Lambda^2 X$.
For two slots the only possible match
to $X$ is the adjoint in $D\otimes\bar D$,
requiring $\mathfrak s'=\mathfrak s$.
Indeed the other pairs are singlets or
doublets for $\mathfrak s'$, with no
other nontrivial semisimple action.
This adjoint has zero $\mathfrak t$
weight. A triple entirely outside $X$
must have an even number of doublet
slots by the central involution of
the doublet ideal, so precisely two.
A conjugate pair is excluded by $\lambda$.
A determinant and line require
$2\chi=\pm\lambda$. The resulting term
and its conjugate give a complex volume.
There is no other pure triple there.
If the mixed adjoint term is absent
we get (a). If present the two ideals
coincide, and faithfulness inside
$\mathfrak{so}(9)$, together with the
charge relation, gives exactly (b).

\emph{An irreducible complex three-space.}
The centre acts on $Y$ by one character.
If nonzero, one or three outside slots
are forbidden by it. Two must be in
$Y\otimes\bar Y$, of zero weight.
Thus the centre acts trivially and the
faithful algebra is semisimple. If
$\mathfrak s$ acts nontrivially on $Y$,
it acts by the complexified vector
representation. Indeed the restriction
to this ideal is isotypic as the other
ideals commute, and three is prime.
The only complex irreducible of
$\mathfrak{su}(2)$ of dimension three
is the adjoint. The other ideals act
trivially by Schur's lemma, so this is
(c).

If $\mathfrak s$ acts trivially on
$Y$, no mixed term is possible.
Besides the two complex volumes the
only candidate is in
$\Lambda^2Y\otimes\bar Y$ or its
conjugate. Since $\Lambda^2Y=Y^*$
by the invariant determinant and
$\bar Y\simeq Y^*$ by compactness,
this needs a nonzero invariant bilinear
form on $Y$. Without it we get (a).
With it the form is nondegenerate
symmetric by irreducibility and odd
dimension. In an orthonormal complex
basis the compact image preserves a
real form of dimension three. For
example, combine the symmetric form
with the Hermitian metric to obtain
an equivariant antilinear map. Its
positive square is scalar by Schur's
lemma, and rescaling gives a real
structure. The image on that real
space must be the full $\mathfrak{so}(3)$
by irreducibility. This gives (d).
This exhausts \eqn{34}, including zero
or coincident frequencies of $R_0$
on different summands. The list uses
no classification of three-form
orbits in dimension nine.

\claim{SG7}{A rank-four flux perturbation is detectable}

Case (a) of \sect{SG6} is impossible. Write
$F=F_*+H$ with $F_*$ the volume multiple
on the three-space and $H$ the nonzero
real part on the six-space. Then
$\gamma(H)$ has real rank four on
$\Sigma$. To check this choose three
orthonormal pairs on the six-space
and absorb the complex phase of the
volume in a pair rotation. In complexified
spinors let $J_j$ denote the product
of the generators in pair $j$. The
$J_j$ commute and have all independent
signs of eigenvalues $\pm i$, with
multiplicity two, by the trace of each
nonempty product. A factor
$\gamma_{2j-1}+i\gamma_{2j}$ in these
coordinates annihilates one sign and
interchanges the other with that sign
by an isomorphism up to a constant,
by factoring out $\gamma_{2j-1}$.
The product of three such factors
therefore maps just one simultaneous
sign space to the opposite one.
The conjugate product acts in reverse.
Their real combination in $H$ has
rank four, as asserted.

For each coordinate unit $x$ in a
basis adapted to the splitting, choose
a unit $w\in W$ with
$\gamma(H)w=\gamma(H)\gamma_x w=0$.
Two codimension-four conditions suffice,
and the choice may depend on the axis.
Then $|b_x(F)w|^2=|b_x(F_*)w|^2$.
The latter equals $4|F_*|^2$ on the
three axes and $|F_*|^2$ on the other
six by Clifford multiplication. Each
value gives $M_{xx}$ by \eqn{12}, so
$\tr M=18|F_*|^2$. But \eqn{13} gives
$\tr M=18(|F_*|^2+|H|^2)$, a
contradiction. In fact the argument
allows any orthogonal perturbation of
spin rank at most four.

\claim{SG8}{The quadric of complex spinors}

We give a dimension test covering
(b)--(d). Consider
\[
 \mathcal N=\{w\in W_\C:\langle w,w\rangle=0\},
 \qquad
 \mathcal I=\{([A],w)\in
       \mathbb P(\mathfrak h_\C)\times W_\C:S(A)w=0\}.
                                                               \tag{35}\label{eq:35}
\]
Dimensions in this test are complex
and $w$ is \emph{not} projectivised.
If $\dim\mathcal I<r-1$, a dense open
part of the irreducible quadric
$\mathcal N$ has zero infinitesimal
stabiliser. This uses the usual dimension
bound for the projection of an algebraic
set. Equivalently, stratify the projective
parameters by matrix rank, solve the
kernel equations on a nonvanishing
minor and add the number of free vector
coordinates. On $\mathcal N$, \eqn{29}
gives $S(q(w))w=0$. Consequently $q$
vanishes on a dense subset and then
on the quadric. A quadratic form
vanishing there is a multiple of the
norm polynomial. This can be checked
by evaluating on each $e_i\pm i e_j$
for an orthonormal basis of $W$.
Since $q$ has mean zero on the unit
sphere, $q=0$, contrary to \sect{SG4}.

For the estimates we recall elementary
spin and $\mathfrak{sl}_2$ facts.
For four spatial rotation frequencies
$\lambda_j$ the spin frequencies are
$(\sum\epsilon_j\lambda_j)/2$ for the
sixteen independent signs as in \sect{NW3}.
We use the complexified formula also
for semisimple elements of the algebras
in the list, conjugating into their
complexified Cartan. For a single
$\mathfrak{sl}_2$ the $d$-dimensional
complex irreducible has weights
$d-1,d-3,\ldots,1-d$ for the usual
diagonal element. A nonzero nilpotent
has a one-dimensional kernel there.
Thus in any direct sum its kernel has
dimension equal to the sum of the
multiplicities of weights zero and one.
These assertions follow from the
monomial basis of $\Sym^{d-1}\C^2$
and complete reducibility. A nonzero
nilpotent direction in $\mathfrak{sl}_2$
ranges over a projective conic of
dimension one.

\sub{Case (b)}

Write the doublet eigenvalues as
$\pm x$ and the central frequency as
$y$ in the chosen scaling. On the real
spatial module the four rotation
frequencies are
\[
                  x+y,\quad x-y,\quad 2x,\quad 2y .
\]
For semisimple elements, twice a spin
frequency is therefore
\[
    (\epsilon_1+\epsilon_2+2\epsilon_3)x+
    (\epsilon_1-\epsilon_2+2\epsilon_4)y .
\]
For $(x,y)\ne(0,0)$ at most four sign
choices give zero. Indeed the ratios
of the first coefficient to the second
are $0,\infty$ each four times and
$2,-2,1/2,-1/2$ each twice, with no
zero pair. Thus the kernel has dimension
at most four over a parameter space of
dimension at most three. The same bound
holds when the simple part is nilpotent
and $y\ne0$ by restriction to the central
weight spaces, since adding a commuting
nilpotent to a nonzero scalar does not
produce a kernel. For a nonzero pure
nilpotent set $y=0$ in the \emph{weight}
calculation. The weights $0,1$ have
multiplicity four each, hence the
kernel has dimension eight on $\Sigma_\C$
over a one-dimensional projective family.
The incidence dimension is at most
$\max(4+3,8+1)=9$.

\sub{Case (c)}

The four frequencies may be taken
as $2x,2x,2x,0$. No nonzero semisimple
element kills any spinor. The weights
$3,1,-1,-3$ have multiplicities
$2,6,6,2$. Thus the projective nilpotents
give incidence dimension at most
$1+6=7$.

\sub{Case (d)}

Here the frequencies are $2x,2y,2y,0$.
The complex spin module is
\[
                 2(\mathbf 2,\mathbf 1)
                      \oplus 2(\mathbf 2,\mathbf 3),          \tag{36}\label{eq:36}
\]
by the weights. Both displayed types
are quaternionic. In detail the defining
doublet of compact $\mathfrak{su}(2)$
has an equivariant antilinear structure
squaring to $-I$ and the odd-dimensional
types here have real structures.
An invariant real submodule has even
complex multiplicity of each quaternionic
type. Indeed its real involution on
that type has to combine the antilinear
structure with a multiplicity map
whose matrix $B$ satisfies $B\bar B=-I$,
implying even dimension by determinant.
If $W=\Sigma$, \eqn{25} gives $\Delta=0$
directly, inconsistent with a moving
flux. Otherwise $r\ge11$ and invariance
force $W_\C=2(\mathbf 2,\mathbf 3)$.

For a nonzero semisimple pair the
weights on this last space are
$\pm x+2j y$, $j=-1,0,1$, each
twice before coincident values are
combined. At most four are zero.
The same bound holds with a nonzero
semisimple part and an additional
commuting nilpotent. The projective
parameter dimension is at most five.
If both parts are nilpotent, including
zero but excluding the zero pair, the
projective dimension is at most three.
The kernel dimension is at most six.
For one nonzero factor this follows
from the tensor dimensions. For two
nonzero nilpotents conjugate them
separately to raising operators. Their
sum is then a diagonal raising operator
on each $\mathbf 2\otimes\mathbf 3
=\mathbf 4\oplus\mathbf 2$, of nullity
two per copy. Hence $\dim\mathcal I
\le\max(4+5,6+3)=9$.

\claim{SG9}{Conclusion for plane waves}

Since $r-1\ge10$, \sect{SG8} excludes all
three actions. If the flux were moving,
take a time where $R_0\cdot F\ne0$.
\S\S\ref{sec:SG4}--\ref{sec:SG5} put us under exactly the
hypotheses of \sect{SG6}, and \S\S\ref{sec:SG7}--\ref{sec:SG8} have
exhausted the list. Thus $\dot F=0$.
By \S\S\ref{sec:SG2}--\ref{sec:SG3} the plane wave is flat or has
simple flux on the high three-plane,
and in either case the full local count
is 32. In particular its spacetime
four-form is simple or zero. This proof
does not assume that extra spinors
come in pairs or that a rotating
homogeneous metric is locally symmetric.

\claim{SG10}{Taking all null limits}

Return to an arbitrary smooth
Lorentzian spin solution of \eqn{6} with
$dG=0$, $N>26$. Fix a point and a
nonzero null vector $k$ there. Let
\[
                 C_k=(\iota_kG)|_{k^\perp/\R k} .             \tag{37}\label{eq:37}
\]
Alternation makes the restriction to
the quotient well defined. We prove
that every such three-form is simple
or zero.

Use the affinely parametrised local
null geodesic with that initial vector.
Take a parallel null frame along it
and null Fermi coordinates $u,v,y$,
with $u$ its affine parameter,
$\partial_v$ the null partner and
$\partial_{y_i}$ a parallel screen
frame on the ray. For completeness,
exponentiate from each point of the
ray in the direction given by the
$v,y$ coordinates in the remaining ten
frame vectors. The resulting coordinates
are regular after shrinking the patch.
Along the ray the metric is the constant
null-frame metric, and the connection
coefficients vanish. Those with a $u$
slot vanish by parallelism and absence
of torsion. Those with both slots in
the other ten directions vanish by
the geodesic equation for the radial
lines at their starting points and
polarisation. Thus all first metric
derivatives vanish along the ray.

For $\epsilon>0$ set
\[
 \begin{split}
   \Phi_\epsilon(u,v,y)&=(u,\epsilon^2v,\epsilon y),\\
   g_\epsilon&=\epsilon^{-2}\Phi_\epsilon^*g,\qquad
   G_\epsilon=\epsilon^{-3}\Phi_\epsilon^*G .
 \end{split}                                                  \tag{38}\label{eq:38}
\]
Taylor expansion with smooth remainder
gives local smooth convergence on a
common smaller patch to
\[
  g_0=2du\,dv+|dy|^2-y^tM(u)y\,du^2,\qquad
  G_0=du\wedge C(u).
\]
Only the two transverse derivatives of
$g_{uu}$ survive beyond the constant
metric, and only the slots $uijk$
of $G$ survive, with their values on
the ray. In particular $C(0)=C_k$,
so $F=C/6$ in the wave conventions.
The smooth limit may be taken through
every finite order by the integral
Taylor formula in $v,y$. No uniform
control on all geodesics at once is
needed.

The spinor count cannot decrease.
This hereditary property goes back
to Blau,
Figueroa-O'Farrill and Papadopoulos~\cite{BFP},
especially section 3.6. Here is an
explicit justification avoiding a
choice of singular spinor normalisation.
For positive $\epsilon$ the pullback
and constant homothety preserve the
Killing equation. Under $g\mapsto c^2g$
and $G\mapsto c^3G$, the Levi-Civita
connection in corresponding frames is
unchanged and the two Clifford terms
have total scale one. Choose smooth
orthonormal frames for the new metrics
regular all the way to $\epsilon=0$,
possible locally since the limiting
metric is nondegenerate. In their spin
frames the connections converge smoothly.
At the base point choose bases of the
$N$-planes of initial data orthonormal for
an auxiliary positive inner product.
A subsequence converges to an independent
frame of size $N$. Parallel transport
along coordinate radial segments in
a star-shaped patch depends smoothly
on the coefficients and the initial
data by the linear ordinary differential
equation. The transported fields converge
with first derivatives on smaller compact
sets. Since they are solutions in every
direction before the limit, so are their
limits. This proves the asserted lower
bound without choosing a convergent
family of the original physical spinors
in a diverging boost frame.

Apply \sect{SG9} in this limit for each null
$k$. We have proved the assertion about
\eqn{37}. We next use the whole family of
directions. A single maximally
supersymmetric limit would give no
such converse.

\claim{SG11}{Detecting a decomposable four-form on null screens}

In a real Lorentzian eleven-space let
$G$ be any four-form. Then
\[
    \text{$C_k$ is simple or zero for every null $k$}
        \quad\Longleftrightarrow\quad
    \text{$G$ is simple or zero}.                              \tag{39}\label{eq:39}
\]
Contraction, restriction and passage to
the quotient preserve simplicity or zero,
giving the reverse implication. For the
nontrivial direction choose null vectors
$k,n$ with $g(k,n)=1$, put $K=k^\flat$,
$N_0=n^\flat$ and let $E$ be their
joint Euclidean complement. Decompose
\[
       G=K\wedge N_0\wedge A+K\wedge B+N_0\wedge C+D
\]
with all other forms on $E$, so $C=C_k$.
Change the null direction, identifying
the new screen by
\[
  k(x)=k+x-\tfrac12|x|^2 n,\qquad
                v(x)=v-\langle x,v\rangle n,\quad x,v\in E .
\]
Direct evaluation gives
\[
 C(x)=C+\iota_xD+x^\flat\wedge A+
                  x^\flat\wedge\iota_x B-\tfrac12 |x|^2 B.    \tag{40}\label{eq:40}
\]
In particular $N_0(k(x))=1$,
$K(k(x))=-|x|^2/2$, $N_0(v(x))=0$
and $K(v(x))=-\langle x,v\rangle$.
If all screens vanish then $C=B=0$
by testing the two poles, and the two
linear terms of \eqn{40} vanish separately
by orthogonality for each $x$. Thus
$G=0$.

Otherwise choose $C\ne0$. Let
$E=X\oplus Y$ with $X$ the three-plane
supporting this simple form. Count
$X,Y$ indices in that order. The tangent
space to the cone of simple triples at
$C$ consists of bidegrees $(3,0),(2,1)$.
One sees this by varying its scale and
the graph of its plane over $X$.
The derivative of \eqn{40} belongs to this
space. Take $x\in Y$. The forbidden
bidegrees $(0,3),(1,2)$ of $\iota_xD$
and $x^\flat\wedge A$ vanish separately,
since in each degree one has no $x$
slot and the other carries $x$.
Varying $x$ gives
$D_{04}=D_{13}=A_{02}=A_{11}=0$.
Take $x\in X$ to eliminate $D_{22}$
in degree $(1,2)$. Only $A_{20},D_{31}$
remain among the linear data.

Change the null partner with $k$ fixed,
taking $n'=n+z-|z|^2 k/2$ and
$v'=v-\langle z,v\rangle k$ for $z\in E$.
This preserves $C$ under the screen
identification, and gives
\[
            A'=A-\iota_z C,\qquad D'=D-z^\flat\wedge C .
\]
For instance evaluate $G(n',k,v',w')$
for the first formula and on four
primed screen vectors for the second.
The $X$ and $Y$ parts of $z$ set these
two terms to zero independently by
the nonzero volume on $X$.

Use \eqn{40} again in that gauge. At each
$x$ its quadratic part belongs to the
tangent space since replacing $x$ by
$\sqrt t x$ traces a straight line in
the cone for $t\ge0$. For any adapted
unit basis vector $x$ the operator
$x^\flat\wedge\iota_x-I/2$ acts on
every coordinate blade by $1/2$ or
$-1/2$, and preserves bidegrees. Thus
$B$ has only degrees $(3,0),(2,1)$.
Polarising between $x\in X$ and
$y\in Y$ gives the forbidden component
$y^\flat\wedge\iota_x B_{21}=0$.
Varying $y$ and $x$ forces $B_{21}=0$.
We obtain $B=bC$ and
$G=(N_0+bK)\wedge C$, proving \eqn{39}.
The parameter $b$ can have either
sign or vanish. No assumption on the
causal type of the support has entered.

\claim{SG12}{Simple flux and spanning currents force flat spinor transport}

By \S\S\ref{sec:SG10}--\ref{sec:SG11} the original flux is
simple or zero at every point. We
give the remaining argument in a
form needing only more than sixteen
spinors once this hypothesis holds.
The real symmetric vector squares
$K$ are Killing and span at each
point as proved in \sect{NW2}. They also
preserve $G$. To recall the sign and
the use of closure, let
$\omega(Y,Z)=\bar\epsilon
\Gamma(Y^\flat\wedge Z^\flat)\epsilon$.
In the convention \eqn{6}
\[
                         d\omega=-\iota_K G .                 \tag{41}\label{eq:41}
\]
One verification works by linearity at
a point with a coordinate four-blade
of nondegenerate support $D$ in a
pseudo-orthonormal frame. For this
blade the Killing connection term is
\[
  \Omega_X=
  \begin{cases}
       -\Gamma(X)\Gamma(G)/6 & X\in D,\\
        \phantom{-}\Gamma(X)\Gamma(G)/12 & X\in D^\perp .
  \end{cases}
\]
These have Majorana adjoint signs
$+,-$ by grades three and five. Take
three distinct frame vectors $X,Y,Z$
and let $s$ be their number in $D$.
In the derivative of $\omega(Y,Z)$
along $X$, the Clifford expression
$\Omega_X^\dagger\Gamma_{YZ}+
\Gamma_{YZ}\Omega_X$ is zero for
even $s$, since $\Gamma(G)$ changes
sign through exactly the factors
in $D$. For odd $s$ the coefficient
of $\Gamma_{XYZ}\Gamma(G)$ is
$-1/3$ for $X\in D$, $1/6$ otherwise.
The cyclic sum vanishes for $s=1$
and for $s=3$ gives
\[
 -\bar\epsilon\Gamma_{XYZ}\Gamma(G)\epsilon
       =\bar\epsilon\Gamma(\iota_Z\iota_Y\iota_XG)\epsilon
       =G(X,Y,Z,K).
\]
This proves \eqn{41} for all four-forms,
independently of derivatives of the
flux. Since $dG=0$, Cartan's formula
gives $\mathcal L_K G=0$.

For a simple $G$ of nondegenerate
support $D$, $X\in D$, $Y\perp D$,
one has
\[
       g(\nabla_X K,Y)
        =-\bar\epsilon\{\Gamma(Y),
                   \Gamma(\iota_XG)\}\epsilon/6=0
\]
by disjoint supports. Since $K$ is
Killing, the skew endomorphism
$X\mapsto\nabla_X K$ preserves the
orthogonal splitting and therefore
the volume multiple $G$. This last
infinitesimal invariance is a polynomial
identity in $G,\epsilon$ after
substitution of \eqn{6}. It extends to
simple null $G$ by approximation by
simple nondegenerate forms, keeping
the spinor fixed at the point. This
uses only an algebraic limit, with
no need to vary a physical solution.
The statement is immediate at $G=0$.
Now $\mathcal L_K G=\nabla_K G$,
so spanning gives $\nabla G=0$.

The curvature of the connection
$\nabla-\Omega$ is therefore the
Levi-Civita spin curvature plus
$[\Omega_X,\Omega_Y]$. For simple
nondegenerate $G$, $\Gamma(G)^2$ is
scalar, and $\Gamma(G)$ anticommutes
with vectors in $D$ and commutes with
those in $D^\perp$. By the two cases
of the formula above this commutator
is a bivector within each summand and
zero for mixed arguments. Membership in
the bivector subspace extends to every
simple null form by the same polynomial
argument. Thus the whole curvature
takes values in the spin Lie algebra.
It kills every Killing spinor.
Equivariance of the current now implies
that the corresponding skew tangent
endomorphism kills each vector square.
Spanning forces this endomorphism,
hence the curvature itself, to vanish.

Flatness gives thirty-two local parallel
sections in a simply connected patch.
This proves Theorem~\ref{thm:gap}, or equivalently \eqn{22}. In particular no limiting argument
has inferred flatness of the original
connection from flatness of limiting
connections. It is the algebraic
four-form information from \emph{all}
null directions followed by \eqn{41}
and the spanning property that gives
the conclusion.

\sub{Identification at maximal supersymmetry}

For solutions of the field equations the classification of
Figueroa-O'Farrill and Papadopoulos~\cite{Max} now gives the four maximal
backgrounds listed after Theorem~\ref{thm:main}. The proof of \eqn{22}
is independent of that classification.
The wave part relies on the precise
relative coefficients in \eqn{6}, visible
in \eqn{23}--\eqn{27}. 

\section{The unique local solution at 26}\label{sec:boundary}

\claim{MB1}{The Michelson wave}

Return to \emph{on-shell} smooth local
source-free eleven-dimensional supergravity.
The assertion at equality is that
when $N=26$ there is just one local
geometry with flux, up to the conventional
scale of the null coordinate and a frame
choice. In the conventions \eqn{2}--\eqn{4}
it is
\[
 \begin{aligned}
       F&=-3e^{123}+e^{145}-e^{167}-e^{246}
                    -e^{257}-e^{347}+e^{356},\\
       M&=\diag(36,36,36,36,36,36,36,9,9),
                 \qquad \dot F=\dot M=0 .                     
 \end{aligned}\tag{42}\label{eq:42}
\]
This is the known wave of
Michelson~\cite[eq.~(3.1)]{Michelson} with $\mu=6$. We must show uniqueness among moving waves and among spacetimes without a prescribed null direction.
The 2002 analysis already reported
uniqueness for waves from a computer
search in commuting families. Counting
all triples by these families would
not suffice here. At most seven real
parameters and 36 rotation directions
cannot parametrise the 84-dimensional
space of transverse triples.

For this count the wave proof of \sect{SG1}
has three pitfalls. Inequality \eqn{24} is
no longer strict. A nonzero map in
\eqn{30} actually exists on certain
ten-planes. And the static frequency
count admits four additional patterns.
There is also a genuine four-form
obstruction to an argument from null
screens alone. We address these issues
in turn, using the on-shell flux
equation for the last one. None of the
steps specific to the boundary is
needed for the strict gap \eqn{22}.

\claim{MB2}{Equality in the compression bound}

Work first on a plane wave, using
$r=\dim W=10$, $k=6$. If a nonzero
tracefree $Z$ gives equality in \eqn{24},
the last bound forces pure degree
three, hence skewness. Since $Z=ZP$
its range lies in $W$. For every unit
$z$ in that range, equality in the
first bound requires
\[
              U\subset\operatorname{span}\{\gamma_i z\}.
\]
Indeed take any one input direction
with nonzero image, beginning an
orthonormal basis with that direction.
The projected lengths on $U$ sum to
$k$ after normalisation only when
all of $U$ belongs to the indicated
span. Since $U\perp z$, \eqn{15} puts
$U$ in the negative eigenspace of
$\gamma(n_z)$. A fixed unit $u\in U$
then has $n_u=-n_z$. Thus the image of
$Z$ belongs to a single positive half
for a fixed $n=n_z$, and by skewness
$Z$ annihilates the negative half.
It commutes with $\gamma_n$, hence as
a pure triple is $\gamma_n\gamma(\alpha)$
for a transverse bivector $\alpha$.
Such bivectors act faithfully on either
half. Their squared Frobenius norms
on the halves agree since
$\tr(\gamma_n\gamma(\alpha)^2)=0$.
This forces $Z=0$, a contradiction.
Thus \eqn{25} still holds.

The argument when $Tw=0$ for a
nonzero $w\in W$ in \sect{SG2} still works.
For positivity of $M$ use a replacement
for the rank-four argument. If
$b_v W=0$ with $|v|=1$, choose nonzero
$w\in W$ with $\gamma_v w\in W$ by
dimension. On both vectors
$T\gamma_v=-\gamma_v T/3$ in the sense
of evaluation. Applying the relation
twice gives $Tw=Tw/9=0$. Thus $M>0$
also at the nonflat boundary.

\claim{MB3}{The exceptional ten-plane in the vertical equation}

Suppose that a nonzero $A$ satisfies
the hypothesis of \eqn{30} with $r=10$.
Use the generic $n$ and the notation
of \eqn{31}. Write
\[
   X=W\cap S_+,\quad Y=W\cap S_-,\quad
   A(x,y)=(P_+ x,P_- y),\qquad N_y x=L_x y .
\]
Here $X,Y$ have dimension two. The
same argument proves that each of
$P_\pm$ is skew and a scalar times
an isometry, by \eqn{31} and its exchanged
version. The scalars have equal
absolute value. Neither map can vanish
as it would force the other zero.
The two-blade in \eqn{31} contains $X$
so it has exactly this support. Thus
$P_+$ preserves $X$, and $P_-$ similarly
preserves $Y$. Normalise the common
scale to one. For unit $x_0\in X$,
$y_0\in Y$ put $x_1=P_+x_0$,
$y_1=P_-y_0$, and
\[
             a=L_{x_0}y_0,\qquad b=L_{x_1}y_0 .
\]
They are orthonormal in $n^\perp$.
The polarised equations give
$L_{x_0}y_1=-b$, $L_{x_1}y_1=a$,
\[
 \begin{aligned}
   \gamma_a(x_0,x_1)&=(y_0,y_1),&
   \gamma_b(x_0,x_1)&=(-y_1,y_0),\\
    P_+&=N_{y_1}^t N_{y_0},&
    P_-&=L_{x_1}^t L_{x_0}.
 \end{aligned}                                                  \tag{43}\label{eq:43}
\]
The actions on pairs are entrywise.
For unit $x\in S_+\ominus X$ one has
\[
  \ker\big(L_{P_+ x}+L_x P_-\big)
       =Y\oplus\operatorname{span}\{\gamma_a x,\gamma_b x\}.
                                                               \tag{44}\label{eq:44}
\]
To see the dimension, multiply by
$L_x^t$. This equates the actions of
$x\wedge P_+x$ and $x_0\wedge x_1$
on the opposite eight in \eqn{31}.
They are orthogonal two-planes, their
actions commute and square to $-I$,
and the product has zero trace by
Clifford conjugation. Thus the kernel
has dimension four. Polarisation
places $Y$ inside. To check the other
two vectors write $x=\gamma_c y_0$ for
a unit $c\perp n,a,b$. Formula \eqn{43}
gives $P_+x=\gamma_c y_1$ and
$P_-\gamma_a x=-\gamma_c x_1=\gamma_a P_+x$.
Then
\[
       L_{P_+x}\gamma_a x + L_x\gamma_a P_+x
                       =2\langle P_+x,x\rangle a=0
\]
by polarisation of $L_x L_x^t=|x|^2 I$.
Use $(-y_1,y_0)$ in place of $(y_0,y_1)$
to obtain the assertion for $b$.
The two vectors are orthonormal and
perpendicular to $Y$, proving \eqn{44}.

After removing $X\oplus Y$, $W$ is
the graph of an isomorphism between
the remaining six-spaces. By \eqn{44}
its map $K$ satisfies
$\gamma_a Kx\in\operatorname{span}
\{x,\gamma_a\gamma_b x\}$ for every $x$.
The complex structure $\gamma_a\gamma_b$
preserves that six-space by \eqn{43}.
A real linear map preserving each
complex line on a complex three-space
is a single complex scalar, by applying
linearity to independent vectors and
their sum. Hence $K=\gamma_c$ for a
fixed $c\in\operatorname{span}\{a,b\}$,
using a new $c$. Since $\gamma_c X\subset Y$
the graph over the entire eight is in
$W$. Direct Clifford multiplication
identifies this graph with the positive
half of
\[
        \gamma_m,\qquad m=\frac{(1-|c|^2)n+2c}{1+|c|^2}.
\]
Thus $S_m^+\subset W$. The failure of
\eqn{30} on such planes is real. If
$W=S_m^+\oplus\langle y_0,y_1\rangle$
for orthonormal negative spinors, a
quarter turn $y_0\mapsto y_1$ on that
pair and $N_{y_1}^tN_{y_0}$ on the
positive half give a nonzero map
satisfying \eqn{30}'s hypothesis, by
polarising the isometry formula.

\sub{Why the exception cannot sustain moving flux}

$U\subset S_m^-$ is nonzero and
$\mathfrak h$-invariant. Every unit
member has Hopf vector $-m$. Thus
$\mathfrak h$ fixes $m$, and $R(w)m$
is independent of unit $w\in W$.
Write $T=\gamma_m\gamma(\alpha)+
\gamma(\beta)$ for transverse forms
of degree two and three. For unit
$w\in S_m^+$ and $i\perp m$,
\[
             \langle e_i,R(w)m\rangle
                      =\langle\gamma_i w,\gamma(\beta)w\rangle .
\]
Indeed $b_m w=2\gamma(\alpha)w+
\gamma(\beta)w$. This quadratic form
has zero trace on that half by tracing
$(1+\gamma_m)\gamma_i\gamma(\beta)/2$.
Since it is constant on the unit
sphere, the constant is zero. For
each such $w$ the eight $\gamma_i w$
span the negative half, so
$\gamma(\beta)w=0$. This skew
off-diagonal operator then vanishes
on both halves. Hence $R_0m=0$ and
$F=m^\flat\wedge\alpha$. Its derivative
$R_0\cdot F$ also has an $m$ leg.
By \eqn{25} its Clifford action compresses
to zero on the positive half, so the
transverse bivector action there
vanishes, forcing $\dot F=0$ as in \sect{MB2}.
Equation \eqn{29} gives static flux over
the whole orbit.

\claim{MB4}{No rotating flux at 26}

Suppose there is motion at $r=10$.
By \sect{MB3}, the implication \eqn{30} must hold
for this particular $W$ because its
failure would already force static flux.
Thus \sect{SG4} applies. If a direction is
fixed by $\mathfrak h$, the single-spinor argument
in \sect{SG5} applies verbatim since it needs
only $r>8$ once \eqn{25} and \eqn{32} hold.
As in \sect{SG5}, $T=iH$, $H$ has trace zero
and $\tr H^2=40/3$, with at least five
eigenvalues $-1$. The minimum squared
trace norm consistent with these five
is $5+25/3=40/3$. Thus the remaining
three eigenvalues are $5/3$. In
particular $W$ is exactly the entire
complex $-1$ eigenspace viewed as real,
and $\Delta W=0$ by \eqn{25}.
Since $R_0$ preserves the chosen
two-plane, $S(R_0)$ commutes with $J$.
Then $\Delta=[S(R_0),T]$ has zero
diagonal blocks for $W\oplus U$,
as $T$ acts by scalar multiples of
$J$ on the two blocks. Its first
column block is zero and it is skew.
Hence $\Delta=0$, again impossible
for moving flux generated by $R_0$.

In the absence of a fixed vector,
\S\S\ref{sec:SG6}--\ref{sec:SG7} apply unchanged. Cases (c)
and (d) have only even real submodule
dimensions divisible by four, excluding
ten. In (c) the complex types of dimensions
two and four are both quaternionic
(the odd symmetric powers of the doublet),
and (d) was checked in \sect{SG8}. In (b)
only the pure nilpotent bound needs
sharpening. The complex invariant
$W_\C$ has a nonzero invariant complement
by compactness of the real action.
A nilpotent of the simple factor has
at least a one-dimensional kernel on
that complement, so it kills at most
seven on $W_\C$. Hence \eqn{35} has
dimension at most eight, strictly
less than $r-1=9$. This again forces
$q=0$, a contradiction. All cases
of motion have been eliminated.

\sub{Alternative block check for the fixed plane}

For a second check repeat \sect{SG5}
through \eqn{33}, with
$K=C+T_1/2$. Here $\dim_{\C} U_c\le3$.
The skew complex matrix for $B$ still
has rank zero or two. Thus its image
$L$ is zero or a totally isotropic
two-plane, and $T_1$ has image $\bar L$.
The one-dimensional real compression
bound of \sect{SG5} is no longer available.

Instead $C(W+JW)\subset\bar L$ since
$K W=0$ and $C$ is complex linear.
Use Hermitian orthogonal complements,
so $W+JW=U_c^\perp$. The complex space
$Z=(U_c+\bar U_c)^\perp$ is invariant
under conjugation, of complex dimension
at least two. As $Z$ is orthogonal to
$\bar L$, skewness implies
$C(Z)\subset U_c$, and hence
\[
                     C(Z)\subset U_c\cap\bar L .
\]
If this intersection is zero, the
real matrix part $2T_2$ has a nonzero
kernel on the real form of $Z$.
Otherwise $U_c$ consists of $L$
and one complex line in $\bar L$,
since $L\perp\bar L$ and
$\dim_\C U_c\le3$. Then
$U_c+\bar U_c=L+\bar L$ has complex
dimension four. The real form of $Z$
has dimension four, but $C$ maps it
into a complex line, so $2T_2$ again
has nonzero kernel. In either case
$T_2=0$ by the invertibility test of
\sect{SG5}.

Now \eqn{33} gives $Tw=-Jw+3T_1w/2$ on
$W$. For unit $w\in W$, skewness and
anticommutation with $J$ give
\[
         a^2=|Tw|^2=1+\tfrac94|T_1w|^2 .
\]
By \eqn{25} this is constant on the unit
sphere, whereas $T_1$ has real rank
at most four. Thus $a=1$, $T_1 W=0$.
Both $L$ and $\bar L$ would then lie in
$U_c$, impossible for a nonzero $L$
since their sum would have complex
dimension four. Hence $T_1=0$.

\claim{MB5}{The four remaining static spectra}

We now reexamine \eqn{26}--\eqn{27} with
$r=10$. Normalise $a=1$ by a constant
change of the affine parameter. All
multiplicities are still even. If
$n_1=n_5=0$ the wave is maximal as
before. For a proper wave the only
possibilities for the number $s$ of
high axes and exceptional multiplicities
are
\[
      (s,n_5,n_1)=(1,0,6),(3,2,4),(5,4,2),(7,6,0).
                                                               \tag{45}\label{eq:45}
\]
Thus $U=U_5\oplus U_1$ consists entirely
of the absolute frequencies $5/3,1/3$.
On the real spin module define the
orthogonal complex structure
\[
     J|_W=T,\qquad J|_{U_5}=-3T/5,\qquad J|_{U_1}=-3T .
\]
For any unit high axis $x$, \eqn{26} maps
a $+i$ spinor in $W_\C$ into frequencies
$1,-5/3$ under $\gamma_x$. For a low
axis the frequencies are $-1,1/3$.
Consequently
\[
   \gamma_x J\gamma_x w=\epsilon_x Jw\quad(w\in W),
       \qquad \epsilon_x=+1\text{ high},\quad -1\text{ low}.
\]
Decompose $J=J_2+J_3$ in its two
possible skew grades. Summing gives
$(5J_2-3J_3)w=(2s-9)Jw$, so
\[
                     J_2 w=\frac{s-3}4 Jw
                                      \qquad(w\in W).         \tag{46}\label{eq:46}
\]
This is a restriction on a single
bivector, even for originally
noncommuting flux components.

\sub{An elementary weight count}

An absolute frequency $\lambda>0$
of a bivector with multiplicity at
least ten requires either one rotation
coefficient of size $\lambda$, or
three of that same size, in a Clifford
normal form $\sum a_j\gamma_{2j-1,2j}$
with $a_j>0$ on $m\le4$ planes.
Indeed the positive frequency
corresponds to subsets of negative
signs having a common weight strictly
below half the total. Each such subset
counts $2^{4-m}$ times. The subsets
form an antichain, with no complementary
pair. For four planes one needs at
least five subsets. A triple below
half leaves only itself at that weight.
Without triples, $k$ singletons leave
at most $\min(3,\binom{4-k}{2})$ pairs,
giving at most four in total. The
empty subset could only occur alone.
For three planes at least three subsets
are needed, forcing the three singletons
by the same argument. For two planes
the two equal singletons would be
exactly half. This proves the claim.
A bivector vanishing on ten spinors is
zero by the earlier bound.

\sub{One or five high axes}

In either case $|\langle J_2|_W,T|_W
\rangle|=5$ in the Frobenius pairing.
Since $T$ has pure degree three, the
pairing on $U$ must cancel this.
For $s=1$, its square is at most
$(16-10/4)(6/9)=9$, using
$\|J_2\|^2\le\|J\|^2=16$.
For $s=5$ and a single blade of size
$1/2$, the upper bound is
$(6/4)(4\cdot25+2)/9=17$. Both are
too small.

The last $s=5$ possibility is
$J_2=(\gamma_{12}+\gamma_{34}+
\gamma_{56})/2$ in suitable axes.
It satisfies
$\|J_2\|^2=12=\tr|J_2|$ by the sign
sums. Since $\langle J_2,J\rangle=
\|J_2\|^2$ and $J$ is orthogonal, $J$
equals the orthogonal polar factor of
$J_2$. Indeed equality is required
on every right singular vector, with
all singular values positive. The
majority sign of three signs gives
\[
     J=\tfrac12(\gamma_{12}+\gamma_{34}+
                       \gamma_{56}+\gamma_{12}\gamma_{34}\gamma_{56}).
\]
The low four-space meets the indicated
six-space. Rotate a unit vector of the
intersection to $e_1$ by a unitary
rotation preserving $J_2$. Then
$\{\gamma_1,J\}=\gamma_1(\gamma_{34}+
\gamma_{56})$ kills $W$, impossible
since its kernel has dimension eight.

\sub{Three high axes}

Now \eqn{46} forces $J_2=0$.
For every low $x$, $\{\gamma_x,J\}$
is a bivector killing $W$, hence zero.
Thus $J$ is an oriented unit volume
on the high three-space. Use $J=i$
on the whole spin module, now complex
eight-dimensional. The three high
generators act as the Pauli matrices
on the first factor of $\C^2\otimes\C^4$.
Indeed the eigenspaces of one high
generator are exchanged by a second,
and their product determines the third.

$T$ commutes with $J$ and therefore
contains only the high volume and terms
with one high and two low slots. This
follows by conjugation by the high
volume, which negates the low axes.
The operator $L=I+JT$ is Hermitian
with eigenvalues $0,8/3,4/3$ on
$W,U_5,U_1$ of complex dimensions
five, one and two. Its partial trace
over the first factor is scalar. Indeed
a two-low product commutes with all
Pauli matrices and acts only on the
second factor. The one-high factor
is traceless on the first. The scalar
is $4/3$ from the full trace.
For a unit generator of $U_5$, let
$E\subset\C^4$ span its two components.
Then
\[
    \tfrac83\le\tr[(I\otimes P_E)L]
                      =\tfrac43\dim E\le\tfrac83 .
\]
Positivity gives $U_1\subset
\C^2\otimes E^\perp$. By \eqn{26} each
high generator maps $U_1$ into $U$
by orthogonality to its image of $W$.
It preserves the tensor support just
found, so preserves $U_1$. The full
two-by-two matrix algebra then gives
$U_1=\C^2\otimes\ell$ for a complex
line $\ell\subset E^\perp$. On the
line orthogonal to $E+\ell$ the partial
trace would be zero, impossible.

\sub{Seven high axes}

The weight count leaves one unit blade
for $J_2$, since three have squared
norm 48. Thus $J=J_2$ by equality of
the squared norms. On a high $x$ the
commutator $[\gamma_x,J]$ kills $W$,
so $x$ is orthogonal to that blade
since a nonzero real Clifford vector
is invertible. The low plane is exactly
the plane of $J$. Let $J=\gamma_8\gamma_9$.
Then $\gamma_8$ is complex conjugation
in appropriate coordinates. It preserves
$W$ because \eqn{26} on a low axis now
reaches only absolute frequency one.
Thus $W,U$ are complexifications of
real spaces of dimensions five and
three in the fixed space of $\gamma_8$.
They determine $T$ completely by
$T|_W=J$, $T|_U=-5J/3$.

On this real eight the maps
$\tau_j=-J\gamma_j$, $1\le j\le7$,
are real skew generators of square
$-1$. The high spin rotations span
the 21 pair products, whose orthogonal
complement among skew matrices is
the span of the seven $\tau_j$ by
trace orthogonality. Every nonzero
member of this complement is invertible.
At a real three-plane the Grassmannian
tangent consists of maps to its
orthogonal complement. A tangent
orthogonal to the spin orbit gives
a skew matrix orthogonal to the 21
products, by filling in the negative
transpose and zero diagonal blocks.
Its rank is at most six so it vanishes.
Thus every such orbit is open and
closed by compactness. Connectedness
of the real Grassmannian gives one
orbit. This proves uniqueness up to
the indicated frame and scale.

For existence one can substitute \eqn{42}
directly in \eqn{18} with $R=0$.
For spatial Clifford volume $+I$ the
rank-ten projection $P=(25I+T^2)/16$
obeys $TP=-3\gamma_8\gamma_9 P$,
and $T(I-P)=5\gamma_8\gamma_9(I-P)$.
The Gram $\sum L_i^tL_i$ is
$55296(I-P)$. In particular the
time equation preserves the kernel.
The companion exact checks multiply
these words and test a trace-preserving
sign change of the flux. This is
the known example, used here also
as a check on constants and signs.

\claim{MB6}{A real obstruction to a converse using only null screens}

For an arbitrary spacetime with at
least 26 spinors, \sect{SG10} and \S\S\ref{sec:MB2}--\ref{sec:MB5}
restrict each screen \eqn{37} to a simple
form, a scaled orthogonal copy of \eqn{42},
or zero. We call the second possibility
the Michelson type. One might expect
that if one such screen is Michelson
then the whole flux must have a null
factor with that triple. This expectation
is \emph{false as an algebraic assertion}.
Here we give a counterexample and then
recover the physical conclusion with
the field equation.

Work on an orthogonal Euclidean
eight-plane in the spacetime. Number
its axes $0,\ldots,7$, all spacelike.
On the four-space of axes $4,\ldots,7$
write
\[
     \omega_1=e^{45}-e^{67},\qquad
     \omega_2=-e^{46}-e^{57},\qquad
     \omega_3=-e^{47}+e^{56}.
\]
The triple \eqn{42}, here denoted $C$,
equals $-3e^{123}+\sum e^i\wedge\omega_i$.
Take the three two-forms and the
quaternionic four-form
\[
 \Omega_i=e^{0i}-e^{jk}+\omega_i
       \quad ((i,j,k)\text{ cyclic in }1,2,3),\qquad
                  G_*=\tfrac12\sum_i\Omega_i\wedge\Omega_i .
                                                               \tag{47}\label{eq:47}
\]
They extend by zero outside the
eight-plane. Then $\iota_{e_0}G_*=C$.
For $I_i$ given by
$\langle I_i x,y\rangle=\Omega_i(x,y)$,
checking on the two four-spaces gives
$I_i^2=-I$, $I_i I_j=-I_k$ cyclically.
Every unit vector $x$ in the eight-plane
belongs to an orthonormal quadruple
$x,I_1x,I_2x,I_3x$, whose complement
is invariant under the three operators.
Repeating there shows that a simultaneous
orthogonal symmetry of all $\Omega_i$
takes $e_0$ to $x$. Hence all unit
contractions are of type $C$.
For an arbitrary null vector let $z$
be its projection to the eight-plane.
If $z=0$ the screen is zero. Otherwise
the seven-space $z^\perp$ within that
plane embeds isometrically in the
screen, and $\iota_z G_*$ uses only
that seven-space. Thus all the null
screen tests hold. Nevertheless
$G_*\wedge G_*$ has absolute coefficient
30 on the eight-plane. A null factor
would force zero. The failure is closely
tied to the ability to vary the support
of the screen as the direction changes.

\claim{MB7}{Recovering the possible spacetime forms}

We now suppose one screen has Michelson
type. Use the frame of \sect{SG11}, scaling
and choosing axes so that $C$ there
is exactly \eqn{42}. Write its Euclidean
screen $E=U^7\oplus Q^2$, where $U$
is the support of $C$. These letters
are spatial, unrelated to the spinor
complement of \sect{SG2}. The contraction
Gram of $C$, namely the matrix of
$|\iota_x C|^2$, is
\[
                \diag(11,11,11,3,3,3,3,0,0) .               \tag{48}\label{eq:48}
\]
Indeed the coordinate triples pairwise
share at most one axis. In particular
$\iota_x C\ne0$ for $0\ne x\in U$.
The scaled orthogonal orbit near $C$
is a smooth submanifold. Its normalisation
is compact and disjoint from the compact
unit simple orbit by support dimension,
so the nearby screens stay in that
scaled orbit.

Let $\mathcal I_C=\{\iota_x C:x\in U\}$.
If a three-form $\Psi$ on $U$ has every
contraction in $\mathcal I_C$, then
$\Psi$ is a scalar multiple of $C$.
Indeed write $\iota_x\Psi=\iota_{Lx}C$
with $L$ linear by \eqn{48}.
Then $\iota_x\iota_{Lx}C=0$ says $Lx$
is proportional to $x$ wherever
$\iota_x C$ has rank six on $U$.
This holds on a dense open set, as
seen by taking $x=e_1$, so
$x\wedge Lx=0$ identically, proving
the assertion.

A tangent vector to the scaled orbit
is $d C+L\cdot C$ for $d\in\R$,
$L\in\mathfrak{so}(E)$. It has no
two-$Q$ slots, and its one-$Q$
component belongs to $Q^*\wedge
\mathcal I_C$. As in \sect{SG11} use bidegrees
for $U,Q$. From the linear term of
\eqn{40} for $x\in U$ the two-$Q$ slots
force $D_{22}=A_{02}=0$, by
orthogonality of the two contributions.
For $y\in Q$ the same test gives
$A_{11}=0$, and the one-$Q$ component
gives $A_{20}\in\mathcal I_C$.
From $x\in U$ the one-$Q$ condition
says the three-forms multiplying
$Q$ directions in $D_{31}$ have
all contractions in $\mathcal I_C$.
Thus $D_{31}=q^\flat\wedge C$.
Changing the null partner as in
\sect{SG11} removes $A$ and $D_{31}$,
leaving just $D\in\Lambda^4 U^*$.

For $y\in Q$ the first variation
is now zero. Therefore the quadratic
term $R_y B=y^\flat\wedge\iota_y B-
|y|^2B/2$ is tangent. A unit $y$
gives $B_{12}=0$ by its eigenvalue
$1/2$ on two-$Q$ blades. The mixed
variation between $x\in U,y\in Q$,
\[
                  x^\flat\wedge\iota_y B+
                            y^\flat\wedge\iota_x B,
\]
is tangent as well. For example the
derivative in direction $y$ at $t x$
is $t$ times this expression. Divide
by $t$ and use continuity of the
tangent spaces. The two-$Q$ part
forces $B_{21}=0$ as $y$ varies.
The one-$Q$ part requires all
contractions of $B_{30}$ to be in
$\mathcal I_C$. We have proved
\[
               G=(N_0+bK)\wedge C+D,\qquad
               D\in\Lambda^4 U^*,\quad b\in\R .              \tag{49}\label{eq:49}
\]

\sub{Null or timelike first factor}

On $x\in U$, \eqn{40} now reads
$C(x)=C+\iota_xD+b R_x C$ and
$\iota_x C(x)=(1+b|x|^2/2)\iota_x C$.
For $b<0$ take $|x|^2=-2/b$. Along
$t x$, $0\le t<1$ the screen stays
nonzero Michelson. At the endpoint
its support is in $U\cap x^\perp$,
so by compactness of the normalised
orbit it must vanish. The same
argument at $-x$, followed by addition,
gives $C=|x|^{-2}x^\flat\wedge\iota_x C$
for every such $x$, impossible.

For $b=0$ the line $C+t\iota_x D$
for $0\ne x\in U$ is nonvanishing
for all real $t$ by contracting with
$x$. Hence its normalisation remains
in the unit Michelson orbit.
If $\iota_x D\ne0$, the limit as
$t\to+\infty$ would have support of
dimension at most six, impossible.
Thus $D=0$ and $G=N_0\wedge C$ is
pure null flux.

\sub{Why a screen comparison alone fails}

Take $y\in Q$, $x\in U$ and $c_y=1-b|y|^2/2\ne0$.
The normalised expansion of \eqn{40} is
\[
 c_y^{-1} C(y+c_y t x)=C+t\big(\iota_xD+
           b y^\flat\wedge\iota_x C\big)+b c_y t^2 R_x C .
                                                               \tag{50}\label{eq:50}
\]
The term $b y^\flat\wedge\iota_x C$ changes the first
derivative as $y$ varies. Comparing second derivatives as if the first
derivatives agreed would therefore give no valid constraint on $b$.
The example \eqn{47} shows that the field equation is needed.
The strict gap uses \eqn{40} only with
simple screens, where the linear
data are all removed and the quadratic
test in \sect{SG11} applies.

\claim{MB8}{The eight-dimensional obstruction is removed by the flux equation}

It remains to handle $b>0$. The
support in \eqn{49} is then Euclidean
eight-dimensional. Divide by the
positive length of $N_0+bK$ to make
$G=e^0\wedge C+D$ on the eight-space,
rescaling the remaining $D$ accordingly.
This normalisation at the point is
only for checking a nonvanishing wedge.
Every unit contraction within the
eight-space is a screen up to its two
zero axes, by adjoining a unit timelike
vector in the orthogonal complement.
It is nonzero since contraction by
$x_0 e_0+u$ gives a component with
$e^0$ determined by $\iota_u C$ and
otherwise gives $x_0 C$ when $u=0$.
By connectedness all unit contractions
are Michelson.

The quadratic form $Q_G(x,x)=|\iota_xG|^2$
on this eight-space is scalar.
At a unit maximum $x$ each of the
three high directions $y$ of
$\iota_xG$ is also a maximum, since
\[
     \tfrac{11}{15} Q_G(x,x)
       =|\iota_y\iota_x G|^2
       =|\iota_x\iota_y G|^2
       \le\tfrac{11}{15} Q_G(y,y)
\]
for unit such $y$, by \eqn{48}. At a unit
minimum the four low directions give
the reversed comparison with $3/15$.
Distinct extreme eigenvalues would
therefore have multiplicities at least
four and five in dimension eight.
Thus $Q_G(x,x)=15|x|^2$ by $e_0$.

For $i=1,2,3$ the triple
$C_i=\iota_{e_i}G$ has $e_0$ as a
high axis, since the contraction has
squared norm eleven. In any triple
of this type contraction by a unit high
axis has singular value three precisely
on the remaining two high axes and
one on the four low axes. Indeed in
\eqn{42} its high part is the three-volume
term contracted, and the low part is
a unit combination of the $\omega_i$,
an orthogonal complex structure by
\eqn{47}. Since $\iota_{e_0}C_i=-\iota_{e_i}C$,
its high three-plane is exactly
$\langle e_0,e_j,e_k\rangle$ with
$(i,j,k)$ cyclic. The form of \eqn{42}
in these planes now requires
\[
          D=\sum_{(i,j,k)\ {\rm cyclic}}
               e^{jk}\wedge L_i+\lambda e^{4567},
             \qquad |L_i|^2=2 ,                                \tag{51}\label{eq:51}
\]
where the $L_i$ are two-forms on the
last four axes acting as orthogonal
complex structures there. In detail,
terms in $D$ with one of the first
three indices would give a pure
low triple in some $C_i$. Those with
three would give a forbidden two-high,
one-low term. With two such indices
they give the low two-form coefficient
of a high unit axis of some $C_i$,
as stated. For a unit low vector in
the last four axes, $Q_G=3+3+\lambda^2$
from the three $\omega_i$, the three
$L_i$ and the last volume. Thus
$|\lambda|=3$. In $G\wedge G/2$
the two volume terms pair with
magnitude nine and the remaining
three pairs have combined magnitude
at most six by Cauchy--Schwarz.
Consequently $G\wedge G\ne0$.

The original flux has a smooth
Euclidean support bundle of the
same rank on a neighbourhood if this
case occurs. Indeed the currents span
and preserve the metric and flux by
\sect{NW2} and \eqn{41}, so their local flows
preserve this algebraic type. In a
local adapted orthonormal coframe,
$*G$ has three covector factors on
the orthogonal complement of this
eight-space. Differentiation of
each wedge term leaves at least two
such factors, even for nonintegrable
distributions. Thus $d{*}G$ vanishes
on eight vectors of the support.
The on-shell flux equation with
nonzero Chern--Simons coefficient
contradicts the nonvanishing of
$G\wedge G$ there. This argument
needs no choice of sign of that
coefficient. It is distinct from a
rank condition on screen contractions.

\claim{MB9}{Conclusion at the boundary}

If all screens are simple or zero
at every point, apply \S\S\ref{sec:SG11}--\ref{sec:SG12}. If
any is Michelson, \S\S\ref{sec:MB7}--\ref{sec:MB8} give pure
null flux there. The Einstein equation
then gives pure radiation Ricci and
\S\S\ref{sec:NW2}--\ref{sec:NW4} put the original solution
locally in plane-wave form. \S\S\ref{sec:MB2}--\ref{sec:MB5}
classify it with all time constraints
included. Thus the local list
at $N\ge26$ consists of the maximal
solutions and \eqn{42}, and \eqn{42} has
exactly 26. The argument invokes both
the Einstein equation and the flux
equation in this version of the
boundary classification. It makes
no assertion about extensions with
sources or modified field equations.

\section{Exclusion of exactly 25 Killing spinors}

\claim{NE1}{A triality criterion for symmetric compressions}

We now treat the last possible count above 24.
It is enough to rule out exactly 25
for the plane waves. If so, every
Penrose limit of a solution with
$N>24$ has at least 26 spinors.
\S\S\ref{sec:SG10}--\ref{sec:SG12} and \S\S\ref{sec:MB6}--\ref{sec:MB9} then yield
maximality or \eqn{42} for the original
on-shell solution.

Here is a proof of the symmetric
compression result of \sect{SG2} on every
real nine-plane $W\subset\Sigma$.
In particular applying it on all such
subplanes would recover the statement
on every larger plane independently
of the norm proof \eqn{24}. It is a
different argument from the vertical
condition \eqn{30}. Suppose $A:W\to\Sigma$
and all the forms
$\langle\gamma_i w,A v\rangle$ are
symmetric on $W$. Choose unit
$u\in W^\perp$ and axis $n=-n_u$.
With $S_+,S_-$ the halves of $\gamma_n$,
put $X=W\cap S_+$, $Y=W\cap S_-$.
Since $u\in S_-$, the negative projection
misses $u$, so $\dim X\ge2$.
Always $\dim Y\ge1$. Write
$A(x,y)=(r,s)$ on $W$, without
assuming the components are separate.
Use $L_x y=N_y x$ as in \sect{SG4} and \sect{MB3}.

For $x_j\in X$ put
$A(x_j,0)=(a_j,b_j)$.
The compression of $x_j\mapsto a_j$
to $X$ is symmetric by the $n$
equation. In its orthonormal eigenbasis
write $a_j=\lambda_j x_j+z_j$,
$z_j\perp X$. Choose a pair $x_0,x_1$
and set $L_j=L_{x_j}$, $b=b_0$.
For arbitrary $(x,y)\in W$ the transverse
equations against $x_j$ give
\[
           L_j s=L_x b_j+L_{a_j}y,\qquad b_1=L_0^tL_1 b .
\]
Eliminate $s$ to obtain
\[
    (L_1^t L_x L_0^t L_1-L_0^t L_x)b
       =((\lambda_0-\lambda_1)I+
                      L_0^t L_{z_0}-L_1^t L_{z_1})y.          \tag{52}\label{eq:52}
\]
Identify the output space with $S_-$
by $L_0$, making $L_0$ the identity.
The remaining unit $L_j$ for an
orthonormal basis anticommute, are
skew and square to $-I$ by the
polarisation of the isometry identity.
The left hand side of \eqn{52} has norm
$2|b|\,|x^\perp|$ where $x^\perp$ is
the component off the chosen pair.
Indeed the operator vanishes on the
two coefficients of the pair and is
$-2 L_{x^\perp}$ on the rest in these
coordinates.

The operator on the right has kernel
containing $Y$, forcing equal scalars
by skewness of the other terms. Its
skew part is the action of
$x_0\wedge z_0-x_1\wedge z_1$
in the triality Clifford system of
\sect{SG4}. The two possible rotation sizes
are the singular values of the two
columns $z_0,-z_1$, by the off-diagonal
form of this bivector. Its half-spin
kernel is zero unless these two sizes
are equal. If equal and positive,
the kernel has dimension four, since
the two unit blade actions commute,
square to $-I$ and their product has
zero trace. Thus for every pair
$\lambda_0=\lambda_1$ and $z_0,z_1$
are orthogonal of equal length, possibly
both zero. The right operator has
rank zero or four.

\sub{Dimension cases in \eqn{52}}

If $\dim X\ge3$, all $b_j=0$.
For any orthonormal triple in $X$
the equalities $L_0 b_j=L_j b_0$
for $j=1,2$ and $L_1 b_2=L_2 b_1$
give this by anticommutation in the
coordinates $L_0=I$. This observation
applies with the two halves exchanged
also.

Whenever $\dim X\ge2$ and all $b_j=0$,
the right side of \eqn{52} vanishes on
the whole negative projection of $W$.
If $\dim X\le4$ that projection has
dimension at least five, ruling out
rank four, so all $z_j=0$. For
$\dim X\ge5$ it is impossible to fit
that many orthogonal equal-length
nonzero $z_j$ into the complement in
$S_+$, giving the same result.
Thus $a_j=\lambda x_j$ and
$s=\lambda y$ for all inputs.
Subtract the scalar inclusion.
The remaining map $(r,0)$ vanishes on
$X$, so $r$ depends only on the
negative projection. The transverse
equations say $N_y r'=N_{y'}r$.
If this projection has dimension
at least three, the same triple
argument forces $r=0$. Otherwise
the $n$ equation against $X$ says
$r\perp X$. Projection dimension one
means $\dim X=8$, so $r=0$.
For projection dimension two,
$\dim X=7$, hence all $r$ lie in
one line. The two $N$ images of
a generator of the line under
independent negative spinors are
independent, again forcing $r=0$.

Finally if $\dim X=2$ and $b\ne0$,
the left side of \eqn{52} as a function on
$W$ has rank $9-\dim Y-2$ by its
norm formula. Thus $\dim Y\ge3$ by
the right side. The preceding two
steps with halves exchanged apply.
This proves the assertion and hence
\eqn{25} at $r=9$.

\claim{NE2}{Embedding a vertical exception in a ten-plane}

Assume $r=9$ and use a generic axis
as in \eqn{30}, with both projections
onto the eights. If a nonzero $A$
satisfies the vanishing hypothesis of
\eqn{30}, the proof of \eqn{31} and its exchanged
version still gives $A(x,y)=(P_+x,P_-y)$
on $W$ with scaled orthogonal skew
maps of the same nonzero scale.
Only a single unit vector in each
intersection is required for these
formulas. Normalise to scale one.
For unit $w\in W$, \eqn{15} and \eqn{30}
give $n_{Aw}=n_w$. By polarisation,
$\langle\gamma_i Aw,A v\rangle
=\langle\gamma_i w,v\rangle$ for all
$w,v\in W$. The skew compression of
$A$ on the odd space has a unit
kernel vector $w_0$.
Then $u=A w_0$ is a unit in $W^\perp$.
Extend $A$ to $W+\R u$ by $Au=-w_0$.
The just derived identity proves all
cross terms of \eqn{30}, and the diagonal
term on $u$ follows from \eqn{30} at $w_0$.
\sect{MB3} puts this enlarged space in the
split form. Consequently $W$ meets
a positive half $S_m^+$ in dimension
at least seven. This axis $m$ is
unique, as two such intersections
would overlap in $W$, whereas
$\gamma_m-\gamma_{m'}$ is invertible
for distinct axes. Thus $\mathfrak h$
fixes $m$ and $R(w)m=c$ is constant
for unit $w\in W$.

Put $X=W\cap S_m^+$ and take nonzero
$y\in W\cap S_m^-$. Write
$T=\gamma_m\gamma(\alpha)+\gamma(\beta)$
with transverse forms of degrees two
and three. Apply \eqn{30}'s hypothesis to
the particular map $b_m-\gamma_c$
on $W$, for which it holds by the
common rotation value. Its diagonal
blocks are $2\gamma(\alpha)$.
Polarising between $x\in X$ and $y$
in the transverse equations gives
\[
          \langle x,[\gamma_i,\gamma(\alpha)]y\rangle=0
                                          \quad(i\perp m).
\]
The commutator is twice the Clifford
vector of $\iota_i\alpha$. The map
$v\mapsto\gamma_v y$ on $m^\perp$
is a scaled isometry onto $S_m^+$.
Thus the skew matrix of $\alpha$ has
rank at most $8-\dim X\le1$, so vanishes.
For the positive-to-negative block
$B$ of $\gamma(\beta)$, the transverse
equation on $X$ gives $B|_X=\gamma_c|_X$,
since each nonzero $x\in X$ has
Clifford images filling the negative
half. We have $\tr(\gamma_v^t B)=0$
for every transverse $v$ by the
trace calculation of \sect{MB3}, with
$\gamma_v$ here restricted to that
same block. If $\dim X=8$ this
gives $c=B=0$. Otherwise let $x_0$
be a unit spanning the complement
of $X$ in $S_m^+$. Write
$B-\gamma_c=z x_0^t$. The trace test
gives $\langle\gamma_v x_0,z\rangle
=-8\langle v,c\rangle$, so
\[
                B=\gamma_c(I-8x_0x_0^t).
\]
In particular $T^2=-|c|^2 I$ on $X$.
By \eqn{25} $a^2=|c|^2$ and $\Delta X=0$.

A Clifford three-form killing seven
dimensions of a chiral eight vanishes.
Its positive diagonal block is skew
of rank at most one, hence zero and
the bivector action there is faithful.
The off-diagonal block has rank at
most one and vanishing vector traces,
which forces zero by the preceding
$x_0$ argument with $c=0$.
Thus $\Delta=0$ and the orbit is
static. No vertical exception is
possible for moving flux.

\claim{NE3}{There is no local count 25}

Suppose a plane wave has exactly
nine extra spinors. the zero case of \sect{SG2}
and \sect{MB2}'s positivity proof use only
$r>8$ given \eqn{25}. In particular
$a>0$. With static flux the matrices
$M$ are constant by intersection, so
$W$ would be $T$-invariant and
$T/a$ an orthogonal complex structure
on a real odd space. This rules out
static flux.

In the moving case \sect{NE2} gives \eqn{30}.
If a spatial direction is fixed, use
the direct argument of \sect{SG5}.
The trace calculation gives
$T=iH$ with $\tr H=0$ and
$\tr H^2=40/3$ as in \sect{MB4}. The
$-1$ complex eigenspace contains
$W+JW$, of complex dimension at
least five. Equality in the same norm
bound makes it exactly five with
complement of eigenvalue $5/3$.
By \eqn{25}, $\Delta W=0$, and $\Delta$
commutes with $J$ by \eqn{29} and the
invariant plane. Hence $\Delta$
vanishes on the full $-1$ eigenspace.
As in \sect{MB4} its other diagonal block
is zero and skewness gives
$\Delta=0$.

If there is no fixed direction, use
\S\S\ref{sec:SG6}--\ref{sec:SG7}. The rank-four test uses only
$r>8$. In (b)--(d) a generic torus
element acts invertibly on $\Sigma$.
In case (b) the two coefficients of
the spin weight in \sect{SG8} cannot vanish
simultaneously, in (c) an odd sum of
three signs is nonzero, and in (d)
the coefficient of the first frequency
is nonzero. This contradicts preservation
of the odd-dimensional $W$ by a skew
invertible operator. All cases have
been eliminated.

The proof for arbitrary on-shell
solutions follows the reduction in \sect{NE1}.
Combining the three cases gives
\[
 \boxed{\quad N>24 \quad\Longrightarrow\quad
          N=32\ \text{or the local wave (42) with } N=26 .\quad}     \tag{53}\label{eq:53}
\]
This uses the boundary argument with
its field equation. It does not follow
by an assumption of evenness. Indeed
the odd wave \eqn{20} shows why such an
assumption in general would be false.

\section{Exact spinor counts and the role of transport}

\claim{QC1}{Odd counts and a failed instantaneous test}

For all the following examples $f=-R$
and the profiles rotate by $e^{-u f}$.
A blank independent entry means zero.
The sign convention for $L_i$ is \eqn{18}.
For an example with nineteen Killing spinors, take
\[
 \begin{aligned}
 F_0&=e^{125}-e^{138}+e^{147}-e^{237}-e^{248}
                           +2e^{345}-e^{358}-e^{367},\\
 f_{69}&=3,\qquad
 \diag M_0=(36,36,9,9,45,18,18,18,9),\\
 (M_0)_{15}&=(M_0)_{26}=-18,\qquad
                 (M_0)_{37}=-9,\quad (M_0)_{48}=9 .
 \end{aligned}                                                \tag{54}\label{eq:54}
\]
Here $\tr M_0=198$. Let $G_L=\sum L_i^t L_i$
and $W_{\rm rot}=T-2S(R)$.
In \eqn{54} $G_L$ and
$G_L+W_{\rm rot}^t W_{\rm rot}$
both have nullity three. All three
additional directions are therefore
preserved, giving $N=19$.

For an example in which the initial kernel shrinks, take
\[
 \begin{aligned}
 F_0&=e^{123}+e^{125}+e^{478},\qquad
                      f_{39}=f_{49}=f_{69}=1,\\
 \diag M_0&=(9,9,6,6,6,3,6,6,3),\\
 (M_0)_{18}&=(M_0)_{35}=3,\qquad
        (M_0)_{27}=(M_0)_{34}=(M_0)_{45}=-3 .
 \end{aligned}                                                \tag{55}\label{eq:55}
\]
Use $G_0=G_L$,
$G_{j+1}=G_L+W_{\rm rot}^t G_j W_{\rm rot}$.
The nullities through order two are
$4,2,2$. Thus only two of the four
initial directions are transported,
giving $N=18$. Equality of consecutive
nullities is sufficient because the
kernels decrease, and equality means
that the earlier kernel is invariant.
For the Michelson example \eqn{42} the
same normalisation gives
$G_L=55296(I-P)$ with the projector
of \sect{MB5}. Flipping the sign of just
the large triple preserves the trace
but reduces the count to sixteen.

\claim{QC2}{Nonparallel flux at exactly three quarters}

The following family shows where the strict inequality
in Theorem~\ref{thm:main} enters. For real $t,b$ take
\[
 \begin{aligned}
 F(u)&=t e^{345}+b(\cos(tu)e^1+\sin(tu)e^2)
                                    \wedge(e^{67}+e^{89}),\\
 M&=\diag(t^2 I_2,4t^2 I_3,(t^2+9b^2)I_4),\qquad f_{12}=t .
 \end{aligned}                                                \tag{56}\label{eq:56}
\]
The metric is symmetric, and the
four-form is nonparallel if $tb\ne0$.
The squared speed of the transverse
triple is $2t^2 b^2$. Thus symmetric
metric and parallel flux are genuinely
different requirements. With
$\Theta=\gamma_{6789}$,
\[
        G_L=576(t^2b^2+2b^4)(I-\Theta),\qquad
                W_{\rm rot}(I+\Theta)=0 .                    \tag{57}\label{eq:57}
\]
Since $\Theta$ is a symmetric tracefree
involution the count is exactly 24
for $b\ne0$. At $b=0$ one has a simple
volume wave or the flat solution,
with 32 spinors. Reversing the rotation
alone gives sixteen for $tb\ne0$.
The family precludes extending the
static-flux claim of \sect{MB4} to 24.
It does not show that a variable
metric profile is possible at 24.

\sub{Exact arithmetic method}

For \eqn{54}--\eqn{57} calculate $L_i,W_{\rm rot}$
by the blade rule of \sect{NW8} with
$\phi=W_{\rm rot}-T=-2S(R)$.
The degree of $G_L$ in each of
$t,b$ in \eqn{57} is at most four.
Hence testing all pairs from
$\{-2,-1,0,1,2\}$ by exact arithmetic
certifies \eqn{57} by interpolation.
For the fixed examples one can count
the nullity of each real symmetric
Gram by its characteristic polynomial.
If $p_0=1$ and
$p_j=-\sum_{i=1}^j p_{j-i}\tr(G^i)/j$,
then it is $16-\max\{j:p_j\ne0\}$.
All of these calculations use the
unrounded Clifford coefficients in
\texttt{supersymmetry\_gap.py} with
\texttt{killing\_clifford.py}. The
stationary checks for seventeen,
nineteen, twenty-four and twenty-six
evaluate the original two spin
blocks as well. The stationarity
refers to the coordinates of the
calculation and does not assert
parallel flux in the solution.

\sub{Scope of the algebraic checks}

The same programs test every basis
triple for \eqn{33}, the
symmetric compression eigenvalues
and all polarised coefficients of
\eqn{13}. Omitting $T_1/2$ gives the wrong mean on all
42 triples carrying just one index
of the plane. The program
\texttt{screen\_algebra.py} uses
exterior products to compare a direct
restriction to \eqn{40} and \eqn{50}, verifies
the quaternionic data of \eqn{47}, and
uses a Lorentzian Clifford product
on all coordinate four-blades to
check the cyclic derivative \eqn{41}
and the simple-blade commutator.
The Lean file checks specific scalar
identities and dimension inequalities,
including the mean without $T_1/2$ and the expansion without the mixed term as
negative controls. None of these
programs verifies all smooth geometry,
the full representation arguments or
the classification theorem. In
particular no sample of backgrounds
is used for the claimed universal
exclusion.

\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Plane wave & Initial kernel & After transport & $N$\\
\midrule
\eqn{20} & 1 & 1 & 17\\
\eqn{55} & 4 & 2 & 18\\
\eqn{54} & 3 & 3 & 19\\
\eqn{56}, $tb\ne0$ & 8 & 8 & 24\\
Michelson \eqn{42} & 10 & 10 & 26\\
\bottomrule
\end{tabular}\par
\smallskip
Both middle columns count extra spinors. The last includes the standard sixteen.
\end{center}
\needspace{24\baselineskip}
\section{Conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $N>24$. If $N>26$, Theorem~\ref{thm:gap}, proved in \sect{SG12}, gives $N=32$. For the remaining values, take the Penrose limit in each null direction at each point of a sufficiently small neighbourhood. The space of Killing spinors of each limit has dimension at least $N$ by \sect{SG10}. By \sect{NE3} the limit cannot have exactly 25. It therefore has at least 26, even if the original count is 25.

Consequently every screen three-form is zero, simple or of Michelson type. If every screen is zero or simple, \sect{SG11} and \sect{SG12} give local maximality. Otherwise \sect{MB7} and \sect{MB8} force pure radiation at a point with a Michelson screen. The local current flows preserve the metric and flux and have open orbits. Thus the reduction of \sect{NW2} and \sect{NW3} applies locally. On the resulting wave, \sect{NE3} excludes 25, and \sect{MB4} and \sect{MB5} leave precisely \eqn{42} at 26. Conversely the calculation in \sect{QC1} gives ten extra spinors for \eqn{42}. Figueroa-O'Farrill and Papadopoulos~\cite{Max} give the list at 32.
\end{proof}

Thus 26 is the largest nonmaximal local count. Michelson's wave is the only nonmaximal solution above 24 up to local isometry preserving the flux. At exactly 24 the family \eqn{56} already admits a symmetric metric with nonparallel flux. On a quotient, the spinors that descend depend on the global identification and the spin structure. The argument gives no corresponding classification of global counts.

\section*{Computations and contributions}
\phantomsection\addcontentsline{toc}{section}{Computations and contributions}
\noindent The source archive contains the exact arithmetic programs described in \sect{QC2}. A second implementation, \texttt{nw8\_sign.py}, differentiates the rotating three-form in a real Clifford representation. For \eqn{20} it gives rank 15 with $\phi=W-T$ and rank 16 if the sign is reversed. For \eqn{55} reversing the sign preserves the sequence of nullities but changes the subspaces. The Lean file covers selected algebraic implications only.
 
\smallskip
To check the sign directly, use $S(R)=-\phi/2$. Differentiating $T$ in the parallel frame gives $[S(R),T]=-[\phi,T]/2$. With $\phi=W-T$ this fixes the minus sign in $d_i$ in \sect{NW8}. 

\smallskip
Bodi Shaibat directed the research programme. OpenAI Codex developed the mathematical arguments, wrote the verification programs and drafted the manuscript. A separate Codex session examined the arguments and identified a sign error in an earlier version of the 17-spinor calculation. ChatGPT assisted with the literature comparison, exposition and editing.

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\small\raggedright

\endgroup
\end{document}